\pdfoutput=1
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array,tabularx,multirow}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,backgrounds,shapes.geometric,cd}
\usepackage{needspace}
\usepackage{float}
\usepackage[noadjust]{cite}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\definecolor{ink}{RGB}{40,40,40}
\definecolor{tealblue}{RGB}{0,110,140}
\definecolor{rust}{RGB}{180,80,30}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue}
\newcommand{\PaperIMeta}[2]{\hypersetup{pdftitle={#1},pdfauthor={#2}}}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefname{section}{Section}{Sections}\Crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}\Crefname{subsection}{Section}{Sections}
\crefname{subsubsection}{Section}{Sections}\Crefname{subsubsection}{Section}{Sections}
\crefformat{equation}{#2(#1)#3}\Crefformat{equation}{#2(#1)#3}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}\renewcommand{\themainthm}{\Alph{mainthm}}
\newtheorem{maincor}[mainthm]{Corollary}
\crefname{mainthm}{Theorem}{Theorems}\crefname{maincor}{Corollary}{Corollaries}
\newtheorem*{itkquestion}{Question~4.13 of \cite{Eto-ITK}}
\theoremstyle{plain}
\makeatletter
\def\LT@makecaption#1#2#3{\LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{\@makecaption{#2}{#3}\endgraf\vskip\baselineskip}\hss}}}
\makeatother
\newcolumntype{L}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newenvironment{itktable}{\centering\footnotesize}{}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\OK}{O_K}
\newcommand{\unit}[1]{\langle #1\rangle}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\fX}{\mathbf{X}}
\newcommand{\fY}{\mathbf{Y}}
\newcommand{\Spec}{\Delta}

\newcommand{\restr}{\le}
\newcommand{\degen}{\trianglelefteq}
\newcommand{\asym}{\lesssim}
\newcommand{\pM}{\preceq_{M}}
\newcommand{\pA}{\preceq_{\mathrm{A}}}
\providecommand{\htt}{\operatorname{ht}}
\providecommand{\pO}[1]{\preceq_{#1}}
\providecommand{\Oall}{\mathsf{O}_{\mathrm{all}}}
\newcommand{\pMp}[1]{\preceq_{M}^{(#1)}}
\newcommand{\pAp}[1]{\preceq_{\mathrm{A}}^{(#1)}}
\newcommand{\pBK}[1]{\preceq_{B,#1}}
\newcommand{\pRHE}[1]{\preceq_{\mathrm{RHE},#1}}
\newcommand{\pMQbar}{\preceq_{M,\Qbar}}
\newcommand{\htp}[1]{\htt_{#1}}
\newcommand{\pRHEp}[2]{\preceq_{\mathrm{RHE},#1}^{(#2)}}
\newcommand{\pIdeal}{\preceq_{\mathfrak a,\mathfrak b}}
\newcommand{\pAK}[2]{\preceq_{\mathrm{A},#1}^{(#2)}}
\newcommand{\pBKp}[2]{\preceq_{B,#1}^{(#2)}}
\newcommand{\KR}{K_{\R}}
\newcommand{\house}[1]{\setbox0=\hbox{$#1$}\mathord{\vrule height\dimexpr\ht0+1.6pt\relax depth\dp0 width0.4pt
  \vbox{\hrule height0.4pt\kern1.2pt\hbox{\kern1pt\copy0\kern1pt}}\vrule height\dimexpr\ht0+1.6pt\relax depth\dp0 width0.4pt}}
\newcommand{\Elow}{L_n}
\newcommand{\Ehigh}{G_n}
\newcommand{\ATG}{\cite{OAI-ATG}}
\newcommand{\ADL}{\cite{OAI-ADL}}
\newcommand{\ALP}{\cite{ALP-LEAN}}
\newcommand{\RHE}{\cite{OAI-RHE}}
\newcommand{\ITK}{\cite{Eto-ITK}}
\newcommand{\dhouse}[1]{\house{\displaystyle #1}}

\ifdefined\FigStyleLoaded \fi
\def\FigStyleLoaded{}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,decorations.pathmorphing,fit,backgrounds}
\providecolor{ink}{RGB}{40,40,40}
\definecolor{fgA}{RGB}{0,95,120}
\definecolor{fgB}{RGB}{190,100,40}
\colorlet{fgG}{black!45}
\colorlet{fgFill}{black!7}
\tikzset{
  fg/.style={font=\footnotesize, >={Stealth[length=2mm]}, line cap=round,
    execute at begin node={\thickmuskip=5mu\medmuskip=4mu\hyphenpenalty=10000\exhyphenpenalty=10000\relax}},
  fg leg/.style={circle, fill=ink, draw=ink, inner sep=0pt, minimum size=4.6pt},
  fg site/.style={circle, fill=white, draw=ink, inner sep=0pt, minimum size=5pt},
  fg ghost/.style={draw=fgG, very thin},
  fg eprA/.style={fgA, line width=1.6pt},
  fg eprB/.style={fgB, line width=1.6pt},
  fg aux/.style={fgG, line width=1.6pt},
  fg proved/.style={->, draw=ink, semithick},
  fg cite/.style={->, draw=ink, semithick, dotted},
  fg cond/.style={fg cite},
  fg interp/.style={-, draw=fgG, semithick, decorate, decoration={snake, amplitude=0.55mm, segment length=2.2mm}},
  fg open/.style={->, draw=fgB, semithick, dashed},
  fg eq/.style={draw=ink, double, double distance=1.6pt, semithick},
  fg eqcond/.style={draw=ink, double, double distance=1.6pt, semithick, dotted},
  fg incl/.style={->, draw=ink, semithick},
  fg box/.style={draw=ink, rounded corners=2pt, align=center, inner sep=3pt, fill=white},
  fg cited/.style={fg box, fill=fgFill},
  fg question/.style={fg box, draw=fgB, dashed, text=ink},
  fg layer/.style={draw=fgG, rounded corners=4pt, inner sep=5pt},
  fg note/.style={font=\footnotesize, text=ink, align=center},
  fg small/.style={font=\footnotesize},
  fg panel/.style={font=\small\bfseries, anchor=north west, inner sep=0pt},
}

\PaperIMeta{Radix Independence of Arithmetic Tensor Preorders}{Tokuhiro Eto}
\hypersetup{pdfsubject={MSC2020: 15A69; 11J68, 11R04, 68Q17},pdfkeywords={asymptotic spectrum of tensors, asymptotic restriction, arithmetic tensor geometry, modular preorder, radix independence, ideal independence, number fields}}

\begin{document}
\sloppy
\makeatletter
\def\@settitle{\begin{center}\baselineskip14\p@\relax\bfseries\@title\end{center}}
\makeatother
\title[Radix independence of arithmetic tensor preorders]{{\Large\MakeUppercase{Radix Independence of}}\\[2pt]{\Large\MakeUppercase{Arithmetic Tensor Preorders}}}
\author{Tokuhiro Eto}
\address{INSA Lyon, Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon, Universit\'{e} Jean Monnet, ICJ UMR5208, 69622 Villeurbanne, France}
\email{eto@math.univ-lyon1.fr}
\subjclass[2020]{Primary 15A69; Secondary 11J68, 11R04, 68Q17}
\keywords{asymptotic spectrum of tensors, asymptotic restriction, arithmetic tensor geometry, modular preorder, radix independence, ideal independence, number fields}

\begin{abstract}
Arithmetic tensor geometry compares tensors through a relaxation of asymptotic tensor restriction that allows both a congruence error and a small archimedean error. We prove that this comparison does not depend on the integer radix used in its definition, first for rational tensors and then for tensors with entries in the ring of integers of any number field. More generally, over a number field, the ideal that governs the congruence error and the ideal that governs the denominators of the local maps may be chosen independently of each other, and the comparison without the block condition is the same for every pair of nonzero proper ideals. The proof passes through an Alp\"oge-type comparison in which the error lattice remains fixed when the radix is changed; arbitrary ideals are handled by an approximation in the lattice of a fractional ideal. We also show that the blocked and the unblocked forms of the comparison agree in every integer radix, extending the dyadic results of Gehring for rational tensors and of Kwok for tensors over number fields. Together with the independence of the coefficient field and of the integral representatives, these results give a well-defined arithmetic preorder on tensors with algebraic entries. Whether this preorder agrees with asymptotic restriction on rational tensors is a question that does not depend on any of these choices; it remains open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{From tensor restriction to arithmetic comparison}\label{sec:classical}

A tensor on a finite set $V$ of legs is an array $T$ of rational numbers indexed by $\prod_{v\in V}X_v$, one finite alphabet $X_v$ for each leg; a matrix is a tensor with two legs. Tensors on the same legs are compared by maps that act on one leg at a time: the tensor $S$ is a \emph{restriction} of $T$, written $S\restr T$, if $S$ is obtained from $T$ by applying one linear map to each leg (\cref{fig:localmaps}). For matrices this is the order by rank.

\begin{figure}[tbp]
\centering
\input{figures/style}
\begin{tikzpicture}[fg,
  cube/.style={draw=ink,semithick,fill=white,line join=round},
  grid/.style={draw=ink,very thin},
  leg/.style={draw=ink,semithick}]
  \def\cub#1#2#3#4#5{\begin{scope}[shift={(#1,#2)}]
    \pgfmathsetmacro\w{0.4*#3}\pgfmathsetmacro\h{0.4*#4}\pgfmathsetmacro\d{0.2*#5}
    \draw[cube] (0,0) -- (\w,0) -- (\w+\d,\d) -- (\w+\d,\h+\d) -- (\d,\h+\d) -- (0,\h) -- cycle;
    \draw[cube,fill=none] (0,\h) -- (\w,\h) -- (\w,0) (\w,\h) -- (\w+\d,\h+\d);
  \end{scope}}
  \def\cubgrid#1#2#3#4#5{\cub{#1}{#2}{#3}{#4}{#5}\begin{scope}[shift={(#1,#2)}]
    \pgfmathsetmacro\w{0.4*#3}\pgfmathsetmacro\h{0.4*#4}\pgfmathsetmacro\d{0.2*#5}
    \pgfmathtruncatemacro\cc{#3-1}\pgfmathtruncatemacro\rr{#4-1}\pgfmathtruncatemacro\ll{#5-1}
    \foreach \i in {1,...,\cc} \draw[grid] (0.4*\i,0) -- (0.4*\i,\h) -- ++(\d,\d);
    \foreach \i in {1,...,\rr} \draw[grid] (0,0.4*\i) -- (\w,0.4*\i) -- ++(\d,\d);
    \foreach \i in {1,...,\ll} \draw[grid] (0.2*\i,\h+0.2*\i) -- (\w+0.2*\i,\h+0.2*\i) -- (\w+0.2*\i,0.2*\i);
  \end{scope}}
  \def\mat#1#2#3#4{\begin{scope}[shift={(#1,#2)}]
    \pgfmathsetmacro\w{0.1*#4}\pgfmathsetmacro\h{0.1*#3}
    \fill[fgFill] (-\w,-\h) rectangle (\w,\h);
    \foreach \i in {0,...,#4} \draw[grid] (-\w+0.2*\i,-\h) -- (-\w+0.2*\i,\h);
    \foreach \i in {0,...,#3} \draw[grid] (-\w,-\h+0.2*\i) -- (\w,-\h+0.2*\i);
    \draw[leg] (-\w,-\h) rectangle (\w,\h);
  \end{scope}}
  \node[fg panel] at (0,2.35) {(a)};
  \draw[leg] (1.3,0.4) -- (0.75,0.4) node[fg leg] {} node[left=2pt] {$\Q^{X_2}$};
  \draw[leg] (1.7,0) -- (1.7,-0.55) node[fg leg] {} node[right=2pt] {$\Q^{X_3}$};
  \draw[leg] (2.3,1.0) -- (2.7,1.4) node[fg leg] {} node[right=2pt] {$\Q^{X_1}$};
  \cubgrid{1.3}{0}{2}{2}{2}
  \node[fg note] at (1.7,-1.0) {target $S$, format $2\times2\times2$};
  \node[font=\normalsize] at (3.75,0.5) {$=$};
  \draw[leg] (7.2,0.4) -- node[above,pos=0.3] {$\Q^{Y_2}$} (5.75,0.4) -- (5.0,0.4) node[fg leg] {};
  \draw[leg] (7.8,0) -- node[right=1pt,pos=0.5] {$\Q^{Y_3}$} (7.8,-0.75) -- (7.8,-1.35) node[fg leg] {};
  \draw[leg] (8.8,1.0) -- node[below right=-1pt,pos=0.6] {$\Q^{Y_1}$} (9.35,1.55) -- (9.8,2.0) node[fg leg] {};
  \mat{5.75}{0.4}{2}{2} \node[above=2pt] at (5.75,0.6) {$A_2$};
  \mat{7.8}{-0.9}{2}{3} \node[right=2pt] at (8.1,-0.9) {$A_3$};
  \mat{9.35}{1.55}{2}{2} \node[left=2pt] at (9.15,1.6) {$A_1$};
  \cubgrid{7.2}{0}{3}{2}{2}
  \node[fg note] at (7.8,-1.75) {supply $T$, format $2\times2\times3$};
  \node[anchor=west,align=left] at (11.1,0.5)
    {$S\restr T$:\\[2pt] $S=(A_1\otimes A_2\otimes A_3)\,T$ exactly,\\[2pt] $A_v\in\Q^{X_v\times Y_v}$ on leg $v$};
  \begin{scope}[yshift=-5.0cm]
    \node[fg panel] at (0,2.35) {(b)};
    \draw[leg] (1.3,0.4) -- (0.75,0.4) node[fg leg] {};
    \draw[leg] (1.7,0) -- (1.7,-0.55) node[fg leg] {};
    \draw[leg] (2.3,1.0) -- (2.7,1.4) node[fg leg] {};
    \cub{1.3}{0}{2}{2}{2} \node at (1.7,0.4) {$S^{\otimes n}$};
    \node[font=\normalsize] at (3.75,0.5) {$=$};
    \draw[leg] (7.2,0.4) -- (5.0,0.4) node[fg leg] {};
    \draw[leg] (7.8,0) -- (7.8,-1.2) node[fg leg] {};
    \draw[leg] (8.8,1.0) -- (9.8,2.0) node[fg leg] {};
    \node[fg box,fill=fgFill] at (5.95,0.4) {$M_2$};
    \node[fg box,fill=fgFill] at (7.8,-0.7) {$M_3$};
    \node[fg box,fill=fgFill] at (9.4,1.6) {$M_1$};
    \cub{7.44}{0.24}{3}{2}{2}
    \cub{7.32}{0.12}{3}{2}{2}
    \cub{7.2}{0}{3}{2}{2} \node at (7.8,0.4) {$T^{\otimes n}$};
    \node[anchor=south east] at (7.25,0.92) {$m$ copies};
    \node[font=\normalsize] at (10.45,0.5) {$+$};
    \cub{11.2}{0}{2}{2}{2} \node at (11.6,0.4) {$G_n$};
    \node[font=\normalsize] at (13.15,0.5) {$+$};
    \cub{13.9}{0}{2}{2}{2} \node at (14.3,0.4) {$L_n$};
    \node[fg note,anchor=north] at (1.7,-0.85) {target at power $n$};
    \node[fg note,anchor=north] at (7.8,-1.4)
      {approximation $P_n$:\ \ $m\le2^{\varepsilon n}$,\ \ $M_v$ over $\Z[1/2]$,\ \ $\htt(M_v)\le Hn$};
    \node[fg note,anchor=north] at (11.75,-0.3) {high error\\ $G_n(x)\in2^{cn}\Z$};
    \node[fg note,anchor=north] at (14.65,-0.3) {low error\\ $|L_n(x)|\le2^{-cn}$};
  \end{scope}
\end{tikzpicture}%
\caption{Local maps in exact restriction and in the arithmetic comparison, for three legs. (a) The target $S$, of format $2\times2\times2$, is obtained from the supply $T$, of format $2\times2\times3$, by one matrix on each leg; the grids show the sizes of the matrices. (b) In \cref{def:pM} one matrix $M_v$ on each leg acts on $m$ copies of $T^{\otimes n}$, and the result $P_n$ need only agree with $S^{\otimes n}$ up to a high (congruence) error $G_n$ and a low (real) error $L_n$, with the bounds shown.}
\label{fig:localmaps}
\end{figure}

For three or more legs restriction is a complicated order, and the questions of algebraic complexity concern its asymptotic form: $S$ is an \emph{asymptotic restriction} of $T$, written $S\asym T$, if for every $n$ the power $S^{\otimes n}$ is a restriction of $2^{o(n)}$ copies of $T^{\otimes n}$. The exponent of matrix multiplication is the growth rate of the rank of the powers of one tensor, and this is a question about $\asym$.

Strassen \cite{Strassen-1987,Strassen-1988,Strassen-1991} showed that $\asym$ is governed by a dual object, the asymptotic spectrum: $S\asym T$ holds if and only if $\varphi(S)\le\varphi(T)$ for every spectral point $\varphi$, a monotone, additive, multiplicative and normalized functional on tensors (\cref{thm:duality}; for a survey see \cite{WZ-survey}). For two legs the only spectral point is the rank. Examples of spectral points include the flattening ranks and certain quantum functionals \cite{CVZ-2018}. Further constructions are in \cite{SDW-2601,ALP-2604,BCFLN-2604}; the asymptotic spectrum is not known in general.

Arithmetic tensor geometry, the subject of the preprint \ATG, compares tensors by a relaxation of asymptotic restriction whose errors are arithmetic. Ordinary restriction asks whether one tensor can be obtained from another by applying local linear maps. Arithmetic comparison relaxes this requirement: the transformed tensor may differ from the target by an error that vanishes modulo a large integer and by an error that is small over the real numbers. The two forms of approximation are imposed simultaneously, at every entry, together with a bound on the complexity of the local maps: their entries are dyadic rationals whose absolute values and denominators are at most $2^{Hn}$ at the $n$-th power. The relation $S\pM T$ of \cref{def:pM} asks for such an approximate restriction of $S^{\otimes n}$ by $2^{o(n)}$ copies of $T^{\otimes n}$, with the congruence error divisible by $2^{cn}$ and the real error at most $2^{-cn}$, for every precision rate $c$ and all large $n$. This definition is written in a particular arithmetic: the maps are dyadic and the congruence error is measured in powers of $2$. The question of this paper is whether the resulting relation depends on this choice of the radix $2$; we show that it does not, over $\Q$ and over every number field, in the scope stated in \cref{sec:main}, and that over a number field the powers of the radix may be replaced by powers of ideals.

On scalars the two errors correspond to two approximate substitutes for an exact restriction. Over $\Q$ one has $\unit1\restr3\unit1$ by the map $\frac13$, but a dyadic map of bounded height cannot invert $3^n$; it can approximate $3^{-n}$ in the real sense, leaving a small real error, or invert $3^n$ modulo $2^{cn}$, leaving an integral error divisible by $2^{cn}$ (\cref{ex:scalar}). In arithmetic tensor geometry both kinds of error arise at once, when traces of tensors over a number field are approximated by dyadic tensors, and neither error controls the other \cite[\S1.3, \S5]{OAI-ATG}; \ATG{} therefore requires its spectral points to be monotone for a comparison that allows both \cite[\S5]{OAI-ATG}. Asymptotic restriction implies the arithmetic comparison \cite[Prop.~4.12]{Eto-ITK} (\cref{prop:asym-in-M}). Whether the converse holds on rational tensors with at least three legs is a different question, asked in the preprint \ITK{} (ITK below) and displayed in \cref{sec:related}; it is open. An argument that rules out both errors at once proves a non-relation $S\not\asym T$ (\cref{ex:W}).

\subsection{Where the base enters, and what a change of base must preserve}\label{sec:dependence}

The definition of the arithmetic comparison contains a choice that the question of ITK does not. It is the prime $2$, which enters \cref{def:pM} three times: in the ring $\Z[1/2]$ of the local maps, in the lattice $2^{cn}\Z$ of the congruence error, and in the precision $2^{-cn}$ of the real error. The prime comes from the source: the approximants of \ATG{} are dyadic tensors and its congruences are modulo powers of $2$ \cite[Thm.~1.1]{OAI-ATG}. Nothing in the question singles it out. Replacing $2$ by an integer $p\ge2$ in all three places gives a relation $\pMp p$ (\cref{def:pM}), and our question is whether $\pMp p$ depends on $p$. Here $\Z[1/p]$ is the ring of rational numbers whose denominator divides a power of $p$, and $\OK[1/p]$ below is the ring of quotients $\alpha/p^k$ with $\alpha\in\OK$ and $k\ge0$.

The scales in which copies, heights and precision are measured can be changed without changing the relation (\cref{rem:dep}). The ring of the maps and the lattice of the congruence error are not of this kind. The ring of the maps determines which denominators a certificate (\cref{sec:twoerror}) may use: in base $3$ the scalar $3^{-n}$ is a legitimate map, in base $2$ it is not, and a certificate for $\unit1\pMp 23\unit1$ must carry an error (\cref{ex:scalar}). The lattice of the congruence error determines which residuals are admissible: at precision $cn=2$ a certificate in base $2$ needs residuals in $4\Z+[-\frac14,\frac14]$ and one in base $3$ needs residuals in $9\Z+[-\frac19,\frac19]$, and neither set contains the other (\cref{fig:twoerror}). So the conditions imposed on a single certificate differ from base to base. A direct change of base by rounding the local maps does not, in general, preserve the divisibility condition: for coprime $p,q$ one has $\Z[1/p]\cap\Z[1/q]=\Z$, and the congruence error, which may be large, stays in $p^{cn}\Z$, which is contained in no $q^{c'n}\Z$ with $c'\ge1$.

The relation, however, is not a single certificate. It asks for certificates for every precision rate and all large $n$, with a height rate chosen after the precision rate, so a change of base need only preserve the existence of certificates. For even $p$ one has ${\pMp p}\subseteq{\pM}$, because $p^{cn}\Z\subseteq2^{cn}\Z$ allows the map entries to be rounded to binary digits \cite[Lemma~5.4]{OAI-ATG} (\cref{rem:oai}); the reverse inclusion, which for $p$ a power of $2$ is a change of scale, and the odd bases, for which $p^{cn}\Z\not\subseteq2^{cn}\Z$, are not treated there.

Over a number field $K$ the comparison appears in two forms, with and without a block condition on the local maps, in the preprints \ADL{} and \RHE{} (\cref{def:rhe,def:blocked}). The ring of integers $\OK$ takes the place of $\Z$: the maps have entries in $\OK[1/2]$, the congruence error lies in $2^{\lceil cn\rceil}\OK$, and the real error is small at every archimedean place. The base enters at the same three places, and the question of the base is the same. The field is a further choice: enlarging $K$ to $K'$ enlarges the ring of the maps and the lattice of the congruence error and adds archimedean places, so a certificate over $K'$ is easier to find, and one asks whether one over $K$ can be recovered from it. For rational inputs Gehring \cite{Gehring-MB} proved that neither the field nor the block condition changes the relation; for inputs with entries in $\OK$, in base $2$, the two statements also appear in Kwok's preprint \cite{Kwok-IT} (\cref{sec:related}), and a short proof of the field part is included in \cref{sec:support}.

Over a number field the places at which the base enters can be separated further. The lattice $p^{\lceil cn\rceil}\OK$ of the congruence error is a power of the ideal $p\OK$, and the condition that $p^{Hn}M$ be $\OK$-integral says that the entries of a local map $M$ lie in $p^{-Hn}\OK$, a power of the inverse of the same ideal. Nothing requires the two ideals to be equal, or to be generated by a rational integer: for nonzero proper ideals $\mathfrak a,\mathfrak b$ of $\OK$ one may ask for the congruence error in $\mathfrak a^{\lceil cn\rceil}$ and for the entries of the local maps in $\mathfrak b^{-Hn}$ (\cref{def:ideal}); a prime ideal above $2$ for the congruence error, with maps over $\OK[1/2]$, is one instance. A smaller ideal $\mathfrak a$ makes the congruence condition stronger and a smaller ideal $\mathfrak b$ admits more denominators, so for two pairs of ideals in general neither set of conditions on a certificate contains the other, and when $\mathfrak a$ and $\mathfrak a'$ are coprime no power of $\mathfrak a$ is contained in $\mathfrak a'$. The question is whether the relation depends on the pair $(\mathfrak a,\mathfrak b)$.

Without an answer to the question of the base, the question of ITK is a family of questions, indexed by $p$, whose members could have different answers, and a proof or a disproof for $\pM$ could be an artifact of the prime $2$. The results of \cref{sec:main} show that it is not, over $\Q$ and over every number field, with and without the block condition, and that over a number field the comparison without the block condition is the same for every pair of ideals.

\subsection{Main results and proof ideas}\label{sec:main}

We call the integer $p\ge2$ in $\pMp p$ the \emph{base} (or radix) of the comparison. Logarithms are written $\ln$, $\log_2$ and $\log_p$, and the word base never refers to them.

\begin{mainthm}[Radix independence; \cref{thm:base-indep}]\label{thmA}
Let $S,T$ be rational tensors on a nonempty leg set and let $p,q\ge2$ be integers, prime or not. Then
\[S\pMp pT\iff S\pMp qT.\]
In particular ${\pMp p}={\pM}$ for every $p$, and $\bigcap_{p\text{ prime}}{\pMp p}={\pM}$.
\end{mainthm}

The proof does not compare certificates in two bases directly. It passes through a relation $\pA$ taken from Alp\"oge's Lean development \cite{ALP-LEAN} (\cref{def:pA}), which ITK proved to agree with $\pM$ on integral tensors \cite[Thm.~4.3]{Eto-ITK}. Alp\"oge's relation has one error instead of two, and its error lattice is $\Z$ itself, for every base: the base enters only through the coefficients $p^{-h}\in(0,1]$ of sign maps. A coefficient $p^{-h}$ can be expanded in base $q$ and truncated; the truncation is a real error, which the relation tolerates, and the integral error is untouched. This changes the base inside $\pA$ (\cref{prop:coeff-base}). The rest of the proof consists of base-$p$ versions of known arguments: ITK's equivalence theorem in base $p$ (\cref{thm:itk43}), which needs a digit lemma in which composite bases cost one more factor than primes (\cref{lem:digits}), and Gehring's scaling lemma in base $p$ (\cref{lem:scaling}), which removes the integrality hypothesis. \Cref{fig:proof} shows the route.

On the dual side, \cref{thmA} concerns the spectral points that are monotone for the arithmetic comparison, called modular (\cref{sec:dual}). A spectral point is monotone for $\pMp p$ for one base exactly when it is monotone for every base (\cref{cor:flat}), so the set of modular spectral points, which the question of \cref{sec:related} asks to be all of $\Spec(V)$, is the same for every base. Radix independence is therefore a property of the dual description of the comparison and not only of the conversion of certificates.

The second result is the same statement over a number field.

\begin{mainthm}[Radix independence over number fields; \cref{thm:rhe-radix}]\label{thmB}
Let $K$ be a number field, let $t,u$ be tensors with entries in $\OK$ on at least two legs, and let $p,q\ge2$ be integers, prime or not. Let $\pRHEp Kp$ denote the $\OK[1/p]$-comparison of \cref{def:rhe}: maps over $\OK[1/p]$, congruence error in $p^{\lceil cn\rceil}\OK$, real error of house at most $p^{-cn}$; for $p=2$ this is the comparison of \RHE. Then
\[t\pRHEp Kpu\iff t\pRHEp Kqu.\]
\end{mainthm}

\Cref{thmB} contains \cref{thmA} for tensors with at least two legs: the case $K=\Q$ of \cref{thmB} is \cref{thmA} on integral tensors (\cref{rem:rhe-p-norm}(d)), and \cref{lem:scaling} passes to rational entries. \Cref{thmA} also allows one leg, which \cref{thmB} does not cover, and its proof is the prototype of that of \cref{thmB}, which runs the route of \cref{fig:proof} over $\OK$: the intermediate relation has the error lattice $\OK$ for every base, its $K$-sign maps carry the entries $0$ and $\pm e_\iota$ of an integral basis, and every estimate is one on the house, that is, at all embeddings of $K$ at once.

Over a number field the statement extends from integer bases to pairs of ideals.

{\renewcommand{\themainthm}{B$'$}\renewcommand{\theHmainthm}{Bprime}
\begin{mainthm}[Independence of the ideals; \cref{thm:ideal}]\label{thmBp}
Let $K$ be a number field, let $t,u$ be tensors with entries in $\OK$ on at least two legs, and let $\mathfrak a,\mathfrak b$ be nonzero proper ideals of $\OK$. Let $\pIdeal$ denote the comparison of \cref{def:ideal}: entries of the local maps in $\mathfrak b^{-Hn}$, congruence error in $\mathfrak a^{\lceil cn\rceil}$, real error of house at most $2^{-cn}$. Then
\[t\pIdeal u\iff t\pRHE Ku.\]
In particular the comparison does not depend on the two ideals.
\end{mainthm}
\addtocounter{mainthm}{-1}}

The ideals $\mathfrak a$ and $\mathfrak b$ need not be related: they may be coprime, and they need not be principal. For $\mathfrak a=\mathfrak b=p\OK$ the relation $\pIdeal$ is $\pRHEp Kp$, up to the scales of \cref{rem:rhe-p-norm}(b), so the statement of \cref{thmBp} contains that of \cref{thmB}. Its proof does not replace the proof of \cref{thmB}: it uses \cref{thmB} and the lemmas from which \cref{thmB} is proved, and follows the same route through Alp\"oge's relation over $\OK$ in an integer base. One step changes in each direction. In the proof of \cref{thmB} a real multiplier is truncated to a rational number with denominator $p^{cn}$, whose product with the congruence error is integral. For an ideal $\mathfrak a$ no such rational number need exist: if $\mathfrak p$ is one of several prime ideals above $2$, the only rational numbers in $\mathfrak p^{-k}$ are the integers. The multiplier is approximated instead by an element of the inverse ideal $\mathfrak a^{-cn}$, at all embeddings at once, which Minkowski's convex body theorem provides (\cref{lem:minkowski}); the same lemma replaces the coefficients $2^{-h}$ by elements of an inverse power of $\mathfrak b$ in the converse direction. Neither ideal may be the unit ideal (\cref{rem:ideal-proper}).

The third result concerns the blocked form of the comparison, in which the local maps of each term are products of matrices from a finite catalogue acting on blocks of bounded length, for every partition of the positions into seeds of bounded size (\cref{def:blocked}); this is the form in which the comparison is used in \ADL.

\begin{mainthm}[Blocked comparison in every base; \cref{thm:rhe-blocked-p}]\label{thmC}
Let $K$ be a number field, let $t,u$ be tensors with entries in $\OK$ on at least two legs, and let $p\ge2$ be an integer, prime or not. Let $\pBKp Kp$ denote the blocked comparison in base $p$ (\cref{def:blocked}); for $p=2$ this is the comparison of \ADL. Then
\[t\pRHEp Kpu\iff t\pBKp Kpu.\]
Consequently, by \cref{thmB}, the blocked comparison does not depend on the base either: ${\pBKp Kp}={\pBKp Kq}={\pRHE K}={\pBK K}$ on $\OK$-tensors.
\end{mainthm}

For $p=2$ and rational inputs, \cref{thmC} is Gehring's theorem ${\pBK K}={\pM}$ \cite[Thm.~1]{Gehring-MB} together with the projection of \cite[\S6]{Gehring-MB}. For $p=2$ and inputs with entries in any number field it is Kwok's \cite[Thm.~17.10]{Kwok-IT}, obtained by a different route: the comparison over $K$ is carried to rational tensors through traces and a norm, Gehring's theorem is applied over $\Q$, and the spectral criterion for the blocked comparison \cite[Lemma~17.2]{Kwok-IT} returns the conclusion to $K$; a second proof in \cite[Prop.~17.11]{Kwok-IT} is a digit argument of the kind used here, on any prescribed partition into blocks whose lengths lie in a range $[q_0,B]$, with $q_0$ depending on the precision. The proof in \cref{sec:blocked} is written for an arbitrary base. It runs Gehring's ordered-power argument \cite[\S\S3--5]{Gehring-MB} over $\OK$ in base $p$; the combinatorics of words is used unchanged, and what changes is the analysis: the house in place of the absolute value, rounding in the lattice $\OK$ at all embeddings at once, the norm in the degenerate case, and divisibility by powers of a possibly composite $p$, for which no valuation is available. \Cref{thmB,thmC} are statements of different kinds, the independence of the base of the unblocked form and the equality of the two forms in each base; the independence of the base of the blocked form is their combination and follows from neither alone. \Cref{thmBp} concerns the unblocked form; a blocked comparison with ideals in place of the base is not considered in this paper.

\begin{maincor}[Equivalence of comparison problems; \cref{prop:one}]\label{corD}
For rational tensors on at least two legs, the statement ``$\preceq\ \subseteq\ \asym$'' has the same truth value whether $\preceq$ is $\pMp p$ for any integer $p\ge2$, or $\pRHEp Kp$ or $\pBKp Kp$ for any number field $K$ and any integer $p\ge2$ (applied to $\OK$-multiples $aS$, $bT$, as in \cref{prop:one}), and whether $\asym$ is taken over $\Q$ or over $K$.
\end{maincor}

\Cref{corD} is proved in \cref{sec:onequestion}. By \cref{thmBp} the relations $\pIdeal$, for nonzero proper ideals of $\OK$, may be added to the list. For rational tensors in base $2$ the field part of \cref{corD} is due to Gehring \cite[\S\S6--7]{Gehring-MB}.

Two further statements support these results and are collected in \cref{sec:support}: the comparison of $\OK$-tensors does not change when the tensors are multiplied by scalars of $K$ that keep them integral (\cref{lem:scaling-K}), nor when they are read over a larger field $K'\supseteq K$ (\cref{thm:field-indep}). The second is a descent along an $\OK$-linear retraction $O_{K'}\to\OK$ fixing $1$, which exists because the quotient $O_{K'}/\OK$ is a finitely generated torsion-free, hence projective, module over the Dedekind ring $\OK$, so that the inclusion $\OK\subseteq O_{K'}$ splits; for the blocked comparison in base $2$ this is \cite[Prop.~17.1]{Kwok-IT}, and with \cref{thmC} it gives the unblocked statement. That the comparison is a preorder compatible with direct sums and tensor products is asserted with a proof sketch in \cite[\S3.2.1.3]{OAI-RHE} and proved in \cite[Lemma~17.9]{Kwok-IT}; for $K=\Q$ it is \cite[Lemma~5.2]{OAI-ATG} (\cref{thm:preorder}). Taken together, these statements and Theorems~\ref{thmA}, \ref{thmB}, \ref{thmBp} and~\ref{thmC} describe one structure (\cref{thm:qbar}, \cref{tab:invariance}). On tensors with algebraic entries there is a relation $\pMQbar$, defined by choosing a number field $K$ that contains the entries, scalars that make the two tensors $\OK$-valued, an integer base, and the blocked or the unblocked form of the comparison; the relation does not depend on any of these choices, the unblocked form may be taken with any pair of nonzero proper ideals in place of the base, it is a preorder compatible with direct sums and tensor products, and it restricts to $\pM$ on rational tensors. The certificates depend on all of these data; the relation they define does not. The variant with the real error controlled at some places only is discussed in \cref{rem:notfollow}, and the scope of the results in \cref{sec:open}.

\begin{table}[tbp]
\begin{itktable}
\caption{Invariance of the arithmetic comparison under a change of the base, of the ideals of the congruence error and of the denominators, of the block condition, of the coefficient ring and of the coefficient field; $p,q\ge2$ are integers, $\mathfrak a,\mathfrak b,\mathfrak a',\mathfrak b'$ are nonzero proper ideals of $\OK$ and $K\subseteq K'$ are number fields; the first row holds on every nonempty leg set, the others on at least two legs.}
\label{tab:invariance}
\begin{tabularx}{\textwidth}{@{}P{2.3cm}P{1.7cm}P{3.1cm}P{4.6cm}L@{}}
\toprule
Change & Inputs & Statement & Known & This paper \\
\midrule
base $p\to q$ & rational & ${\pMp p}={\pMp q}$ & ${\pMp p}\subseteq{\pM}$ for even $p$ \cite[Lemma~5.4]{OAI-ATG} & \cref{thmA} (\cref{thm:base-indep}) \\
\addlinespace[2pt]
coefficient ring $\Z[1/2]\to\OK[1/2]$ & rational & ${\pBK K}={\pRHE K}={\pM}$ & \cite[Thm.~1, \S6]{Gehring-MB}, \cite[\S A2]{OAI-ADL} & \\
\addlinespace[2pt]
base $p\to q$ over $\OK$ & $\OK$-valued & ${\pRHEp Kp}={\pRHEp Kq}$ & & \cref{thmB} (\cref{thm:rhe-radix}) \\
\addlinespace[2pt]
ideals $(\mathfrak a,\mathfrak b)\to(\mathfrak a',\mathfrak b')$ & $\OK$-valued & ${\pIdeal}={\preceq_{\mathfrak a',\mathfrak b'}}={\pRHE K}$ & & \cref{thmBp} (\cref{thm:ideal}) \\
\addlinespace[2pt]
block condition & $\OK$-valued & ${\pRHEp Kp}={\pBKp Kp}$ & $p=2$: \cite[Thm.~17.10, Prop.~17.11]{Kwok-IT} & every $p$: \cref{thmC} (\cref{thm:rhe-blocked-p}); hence ${\pBKp Kp}={\pBKp Kq}$ \\
\addlinespace[2pt]
field $K\to K'$ & $\OK$-valued & ${\pRHEp Kp}={\pRHEp{K'}p}$ & rational inputs: \cite[\S\S6--7]{Gehring-MB}; $p=2$: \cite[Prop.~17.1]{Kwok-IT} (blocked), with \cite[Thm.~17.10]{Kwok-IT} (unblocked) & direct proof: \cref{thm:field-indep} \\
\addlinespace[2pt]
scalars $a,b\in K^\times$ & $t,u,at,bu$ $\OK$-valued & $t\preceq u\iff at\preceq bu$ & $p=2$: \cite[\S3.2.1.3]{OAI-RHE}, \cite[Lemma~A.3]{OAI-ADL}, \cite[Lemma~17.9]{Kwok-IT}; $K=\Q$: \cite[\S2]{Gehring-MB} & every $p$: \cref{lem:scaling,lem:scaling-K} \\
\addlinespace[2pt]
field $\Q\to\Qbar$ & algebraic & $\pMQbar$ well defined, equal to $\pM$ on rational tensors; a preorder compatible with $\oplus$, $\otimes$ & preorder, $p=2$: \cite[\S3.2.1.3]{OAI-RHE} (sketch), \cite[Lemma~17.9]{Kwok-IT}; $K=\Q$: \cite[Lemma~5.2]{OAI-ATG} & \cref{thm:qbar} \\
\bottomrule
\end{tabularx}
\end{itktable}
\end{table}

\subsection{Relation to previous work}\label{sec:related}

The two-error modular preorder is \cite[Def.~5.1]{OAI-ATG}, read as in \cite[Def.~4.1]{Eto-ITK}, and Alp\"oge's relation, from his Lean development \cite{ALP-LEAN}, is stated as in \cite[Def.~4.2]{Eto-ITK}. The blocked comparison is \cite[Def.~A.2]{OAI-ADL}, extended from totally imaginary fields to all number fields in \cite{Gehring-MB}, and the $\OK[1/2]$-comparison is \cite[Defs.~3.30--3.31]{OAI-RHE}. The preprints \ATG{} and \ADL{} are companion papers of OpenAI's proof of the extended Riemann hypothesis, and inside that proof the preorder at work is the blocked comparison of \ADL, for tensors over a totally imaginary field \cite[\S1]{Eto-ITK}; the preprint \RHE, OpenAI's proof of the Riemann hypothesis for elliptic curves over $\Q$, rests on \ATG{} and uses the $\OK[1/2]$-comparison of its Definitions~3.30--3.31 \cite[\S1]{Eto-ITK}, \cite[\S3.2.1.3]{OAI-RHE}.

ITK proves ${\pA}={\pM}$ on integral tensors \cite[Thm.~4.3]{Eto-ITK} and ${\asym}\subseteq{\pM}$ \cite[Prop.~4.12]{Eto-ITK} (\cref{prop:asym-in-M}), records the behaviour of the relation under changes of its clauses \cite[Table~2]{Eto-ITK}, and asks the following question, which this paper takes as its starting point.

\begin{itkquestion}
On rational tensors with at least three legs, is $\pM$ equal to $\asym$?
\end{itkquestion}

\noindent The question is numbered 4.7 in the versions of ITK cited by \cite{Gehring-MB,Gehring-Q47}, and 4.13 in the version cited here. For two legs the answer is positive \cite[\S5.1]{OAI-ATG}, both relations being the order by rank; for three legs Gehring \cite[Thms.~1 and~2]{Gehring-Q47} proves it when all flattening ranks of one of the two tensors are at most $2$, by the classification of concise $2\times2\times2$ tensors \cite[Thm.~1.10, arXiv v2]{CGZ-2212} and the non-relation of \cref{ex:W}, and when the target is diagonal and the supply has tight support, by his simultaneous-types lemma and Strassen's tight-support matching. The flattening ranks are monotone for $\pM$ \cite[Lemma~5.2]{OAI-ATG}, \cite[Lemma~5]{Gehring-Q47}, and no spectral point is known not to be. In Strassen's dual form the question asks whether every spectral point is monotone for $\pM$ (\cref{prop:spec}). For the function-field analogue, in which equality holds, see \cref{sec:twoerror}.

Of \cref{thmA}, the inclusion ${\pMp D}\subseteq{\pM}$ for even $D$ is \cite[Lemma~5.4]{OAI-ATG} (\cref{rem:oai}). The known cases of \cref{thmC} and of the field independence of \cref{thm:field-indep} are the following. For rational inputs in base $2$, ${\pBK K}={\pM}$ is \cite[Thm.~1]{Gehring-MB}, ${\pRHE K}={\pM}$ follows by the projection of \cite[\S6]{Gehring-MB}, \cite[\S A2]{OAI-ADL} (for $K=\Q$, \cite[proof of Thm.~3.27]{OAI-RHE}), and the change of field from $K$ to $K'\supseteq K$ is \cite[\S7]{Gehring-MB}. For $\OK$-valued inputs in base $2$, which ITK leaves open in its \S9.5, the equality of the blocked and the unblocked comparison and the descent of the blocked comparison along a finite extension were also obtained by Kwok \cite[Prop.~17.1, Thm.~17.10, Prop.~17.11]{Kwok-IT}. Apart from this inclusion, Theorems~\ref{thmA}, \ref{thmB} and~\ref{thmBp}, \cref{cor:flat}, and \cref{thmC} for bases other than $2$, do not occur in the sources above. The comparison relations defined in these sources measure the congruence error by powers of a rational integer. The approximation step of \cref{lem:minkowski}, Minkowski's theorem in the lattice of a fractional ideal followed by rounding along a basis, is used in \cite[\S3.2.2.3, ``Approximating the coefficients in a fractional ideal'']{OAI-RHE} for a different purpose, the approximation of the coefficients of an expansion inside one certificate. The device by which \cite[Lemma~17.9]{Kwok-IT} replaces the B\'ezout step of \cite[Lemma~5.2]{OAI-ATG} in the proof of the preorder property, an exact decomposition of the target through one nonzero entry of the supply with the scalars rounded in $\OK$ at the end, is the one of the sketch in \cite[\S3.2.1.3]{OAI-RHE} and of \cite[Lemma~A.3]{OAI-ADL}. Kwok also shows \cite[Cor.~17.13 and the discussion following it]{Kwok-IT} that a pair of tensors over a number field $K$ of degree $d$ can be replaced by $d$ pairs of rational tensors on the same legs, built from traces, without changing the truth value of either the arithmetic or the asymptotic comparison; for each number of legs, the question of ITK is therefore equivalent to the inclusion ${\pRHE K}\subseteq{\asym_K}$ on tensors over $K$ (\cref{sec:open}). The scaling lemma (\cref{lem:scaling}) is the argument of \cite[\S2]{Gehring-MB} written for base $p$.

Nilsson \cite{Nilsson-PR} fixes one spectral point and proves that its arithmetic estimate at several primes reduces to the prime $2$, and to a comparison of all pairs at one binary precision rate with single zero-one local maps \cite[Thm.~1]{Nilsson-PR}; in \cite[\S4]{Nilsson-PR} he shows that this estimate implies monotonicity for the two-error comparison. Rodgers \cite[Thm.~2.2]{Rodgers-R2} gives a criterion for a fixed functional at one prime, or at one integer base $b\ge2$, with an exact congruence. These results concern a fixed functional, whereas \cref{thmA} concerns the comparison relation itself, for each fixed pair of tensors, and \cref{thmB,thmBp} the comparison over a number field, in an integer base and for a pair of ideals. By \cite[\S4]{Nilsson-PR} and \cref{cor:flat}, a spectral point with Nilsson's estimate at the prime $2$ is monotone for $\pMp p$ for every integer $p\ge2$ (Nilsson's \S4 is stated for a dyadic supply; \cref{lem:scaling} removes this restriction).

\section{Tensors and comparison relations}\label{sec:preorders}

Throughout, the smaller tensor stands on the left: $S$ is the \emph{target}, $T$ the \emph{supply}, and every relation $S\preceq T$ below means that $S$ is obtained from $T$.

\subsection{Tensors, restriction, degeneration, asymptotic restriction}\label{sec:tensors}

Let $V$ be a finite set of \emph{legs} and $\fX=(X_v)_{v\in V}$ finite nonempty alphabets. A tensor of format $\fX$ over a commutative ring $R$ is a map $T:\prod_vX_v\to R$; unqualified, $T\in\Q^{\fX}$. The tensor $T$ is \emph{integral} if $T\in\Z^{\fX}$. We write $\|T\|_1=\sum_x|T(x)|$ and $\|T\|_\infty=\max_x|T(x)|$. The Kronecker product $S\otimes T$ is taken leg by leg, so $T^{\otimes n}$ has alphabets $X_v^n$ and the same leg set. The direct sum $S\oplus T$ has alphabets $X_v\sqcup Y_v$. The unit tensor is $\unit r=\sum_{i\le r}\bigotimes_ve_i$, and $\unit m\otimes T$ is the direct sum of $m$ copies of $T$, with $\unit0\otimes T=0$ \cite[Def.~2.1, \S4.2]{Eto-ITK}. A matrix $A_v\in\Q^{X_v\times Y_v}$ acts on the leg $v$ of a tensor $T\in\Q^{\fY}$ by $((\bigotimes_vA_v)T)(x)=\sum_yT(y)\prod_vA_v(x_v,y_v)$; \cref{fig:localmaps} shows the shapes involved, in exact restriction and in the arithmetic comparison of \cref{sec:twoerror}.

\begin{definition}[Restriction, degeneration, asymptotic restriction; {\cite[Defs.~2.4, 2.5, 2.7]{Eto-ITK}}]\label{def:restr}
Let $S\in\Q^{\fX}$ and $T\in\Q^{\fY}$ be tensors on the same legs.
\begin{align*}
S\restr T\quad&\text{if}\quad S=\Big(\bigotimes_{v\in V}A_v\Big)T\ \text{ for rational matrices } A_v\in\Q^{X_v\times Y_v};\\
S\degen T\quad&\text{if}\quad \Big(\bigotimes_{v\in V}A_v(\epsilon)\Big)T=\epsilon^eS+O(\epsilon^{e+1})\ \text{ for some } e\ge0 \text{ and matrices } A_v(\epsilon) \text{ over } \Q[\epsilon];\\
S\asym T\quad&\text{if}\quad S^{\otimes n}\restr\unit{r_n}\otimes T^{\otimes n}\ \text{ for all } n, \text{ for some integers } r_n=2^{o(n)}.
\end{align*}
For $T\ne0$ the last condition is equivalent to: for every $\eta>0$ and all large $n$, $S^{\otimes n}\restr\unit m\otimes T^{\otimes n}$ for some $m\le e^{\eta n}$.
\end{definition}

Then $S\restr T\Rightarrow S\degen T\Rightarrow S\asym T$, the second implication by Bini's interpolation \cite{Bini-1980}, \cite[Prop.~15.26]{BCS-1997}. Both implications are strict: the tensor $W$ of \cref{ex:W} is a degeneration but not a restriction of $\unit2$, and the $2\times2$ matrix multiplication tensor is an asymptotic restriction of $\unit6$, since its asymptotic rank is $2^{\omega}<6$, where $\omega<2.39$ is the exponent of matrix multiplication \cite[Ch.~15]{BCS-1997}, but not a degeneration of $\unit6$, since its border rank is $7$ \cite{Landsberg-2006}.

A \emph{spectral point} is a map $\varphi$ from tensors on $V$ to $\R_{\ge0}$ that is $\restr$-monotone, additive under $\oplus$, multiplicative under $\otimes$, and satisfies $\varphi(\unit r)=r$; the set of spectral points is the asymptotic spectrum $\Spec(V)$. The flattening ranks $\rk_{A|B}(T)$, the rank of $T$ as a matrix with rows indexed by $\prod_{v\in A}X_v$ for a bipartition $V=A\sqcup B$, are spectral points.

\begin{theorem}[Strassen's duality \cite{Strassen-1988}; {\cite[Thm.~2.10]{Eto-ITK}}, \cite{WZ-survey}]\label{thm:duality}
For $|V|\ge2$: $S\asym T$ if and only if $\varphi(S)\le\varphi(T)$ for all $\varphi\in\Spec(V)$.
\end{theorem}

\subsection{The two-error modular preorder in base \texorpdfstring{$p$}{p}}\label{sec:twoerror}

The comparison is defined with an integer base $p\ge2$, which enters through the ring of the local maps, the lattice of the congruence error and the scale of the real error. The base $2$ is the one of \ATG{} and ITK.

\begin{definition}[Two-error modular preorder in base $p$; for $p=2$, {\cite[Def.~4.1]{Eto-ITK}}, after {\cite[Def.~5.1]{OAI-ATG}}]\label{def:pM}
Let $p\ge2$ be an integer. For $a\in\Z[1/p]$ write $\htp p(a)\le h$ if $|a|\le p^h$ and the reduced denominator of $a$ is at most $p^h$; for a matrix, $\htp p(M)\le h$ means that every entry satisfies this. The relation $S\pMp pT$ holds if for every real $\varepsilon>0$ and every integer $c\ge1$ there are $H,N\in\N$ such that for every $n\ge N$ there exist an integer $m$, matrices $M_v$ and tensors $\Ehigh,\Elow\in\Q^{\fX^n}$ with
\begin{equation}\label{eq:pM}
S^{\otimes n}=\Big(\bigotimes_{v\in V}M_v\Big)\big(\unit m\otimes T^{\otimes n}\big)+\Ehigh+\Elow
\end{equation}
and
\begin{align*}
0\le m\le2^{\varepsilon n}&\qquad\text{(number of copies of $T^{\otimes n}$)},\\
M_v\in\Z[1/p]^{X_v^n\times([m]\times Y_v^n)},\ \ \htp p(M_v)\le Hn&\qquad\text{(local maps)},\\
\Ehigh(x)\in p^{cn}\Z\ \text{ for all }x&\qquad\text{(high error)},\\
|\Elow(x)|\le p^{-cn}\ \text{ for all }x&\qquad\text{(low error)}.
\end{align*}
We write $\pM$ for $\pMp2$ and $\htt$ for $\htp2$; this is the two-error modular preorder of \ATG{} and ITK.
\end{definition}

The data $(m,(M_v)_v,\Ehigh,\Elow)$ in \eqref{eq:pM} are called a \emph{certificate} at the power $n$. Here $\Ehigh$ is the \emph{high} (congruence) error and $\Elow$ the \emph{low} (real) error, named after the two cutoffs $p^{cn}$ and $p^{-cn}$. ITK writes $K$ for the height rate; we write $H$, since $K$ will be a number field.

\begin{remark}[What depends on $p$]\label{rem:dep}
Changing $2^{\varepsilon n}$ to $e^{\varepsilon n}$ makes no difference under $\forall\varepsilon$; changing $p^{Hn}$ to $2^{Hn}$ none under $\exists H$; changing the low-error scale $p^{-cn}$ to $2^{-cn}$ none under $\forall c$. What re-parametrization cannot change is the ring $\Z[1/p]$ of the maps and the lattice $p^{cn}\Z$ of the high error: these two are what change with the base. \Cref{thm:base-indep} shows that these choices do not matter either.
\end{remark}

\subsubsection*{What the two errors mean}
Write $P_n:=(\bigotimes_vM_v)(\unit m\otimes T^{\otimes n})$ for the \emph{approximation term} of \eqref{eq:pM} and $R_n:=S^{\otimes n}-P_n$ for the \emph{residual}. The two error conditions say that at every entry
\begin{equation}\label{eq:residual}
R_n(x)\in p^{cn}\Z+[-p^{-cn},p^{-cn}].
\end{equation}
This is a condition on the distance from $R_n(x)$ to the lattice $p^{cn}\Z$, not on $|R_n(x)|$: the residual may be as large as the height bound permits, provided it is within $p^{-cn}$ of a multiple of $p^{cn}$ (\cref{fig:twoerror}). Equivalently, in normalized form,
\[\operatorname{dist}\big(p^{-cn}R_n(x),\,\Z\big)\le p^{-2cn},\]
since $R_n(x)=p^{cn}z+e$ with $z\in\Z$ and $|e|\le p^{-cn}$ holds if and only if $p^{-cn}R_n(x)-z=p^{-cn}e$ has absolute value at most $p^{-2cn}$.

\begin{figure}[tbp]
\centering
\input{figures/style}
\begin{tikzpicture}[fg]
  \node[fg panel] at (0,2.35) {(a)};
  \node[anchor=west] at (0.7,2.2) {values $P$ with $1-P\in4\Z+[-\tfrac14,\tfrac14]$};
  \begin{scope}[xshift=0.6cm,x=1.45cm]
    \draw[->,draw=ink] (-0.4,0) -- (10,0);
    \foreach \k in {1,5,9} {
      \draw[fgA,line width=3.2pt,line cap=butt] (\k-0.25,0) -- (\k+0.25,0);
      \draw[draw=ink] (\k,-0.2) -- (\k,0);
      \node[anchor=north] at (\k,-0.2) {$\k$};
    }
    \fill[ink] (5.25,0) circle (2.2pt);
    \draw[draw=ink,thin] (5.29,0.1) -- (5.6,0.55);
    \node[anchor=west,inner sep=1pt] at (5.62,0.65) {$P=\tfrac74\cdot3=\tfrac{21}4$};
    \node[anchor=north] at (1,-0.55) {target};
    \draw[draw=ink,thin] (5.25,-0.12) -- (5.25,-1.0);
    \draw[draw=ink,thin] (5,-0.6) -- (5,-1.0);
    \draw[draw=ink,semithick,-{Stealth[length=1.5mm]}] (5.25,-0.9) -- (5,-0.9);
    \node[anchor=west] at (5.3,-0.85) {low error $-\tfrac14$,\ \ $\big|{-}\tfrac14\big|=2^{-2}$};
    \draw[draw=ink,semithick,->] (5,0.16) .. controls +(-0.7,1.05) and +(0.7,1.05) ..
      node[above=1pt] {high error $-4\in2^2\Z$} (1,0.16);
  \end{scope}
  \begin{scope}[yshift=-3.0cm,xshift=6.0cm]
    \node[fg panel] at (-6.0,1.15) {(b)};
    \node[anchor=west] at (-5.3,1.0) {residuals allowed for $cn=2$};
    \foreach \y/\p/\half/\pts/\col in {0/4/0.125/{-8,-4,0,4,8}/fgA,-1.15/9/0.0556/{-9,0,9}/fgB} {
      \draw[->,draw=ink] (-5.3,\y) -- (5.6,\y);
      \foreach \k in \pts {
        \draw[\col,line width=3.2pt,line cap=butt] ({0.5*\k-\half},\y) -- ({0.5*\k+\half},\y);
        \draw[draw=ink] ({0.5*\k},\y-0.2) -- ({0.5*\k},\y-0.06);
        \node[anchor=north] at ({0.5*\k},\y-0.2) {$\k$};
      }
    }
    \node[anchor=west,align=left] at (5.75,0) {base $2$:\ \ $4\Z+[-\tfrac14,\tfrac14]$};
    \node[anchor=west,align=left] at (5.75,-1.15) {base $3$:\ \ $9\Z+[-\tfrac19,\tfrac19]$};
  \end{scope}
\end{tikzpicture}%
\caption{The two-error condition of \cref{def:pM} on one entry, drawn to scale. (a) The second diagonal entry of \cref{ex:matrix} for $n=1$ and $c=2$, in base $2$: the target value is $1$, and the local map $\frac74$ sends the supply value $3$ to $P=\frac{21}4$. The admissible values of $P$ are the thick intervals of half-width $2^{-cn}=\frac14$ around the points of $1+4\Z$; here $P$ is an end point of the interval around $5$. The low error $-\frac14$ leads from $P$ to the lattice point $5$ and the high error $-4$ from there to the target. (b) The admissible residuals \eqref{eq:residual} for $cn=2$ in base $2$ and in base $3$. The points $4$ and $9$ each lie in exactly one of the two sets, so neither set contains the other; \cref{thm:base-indep} shows that the asymptotic relations defined with them coincide.}
\label{fig:twoerror}
\end{figure}

The height bound cannot be dropped: without it every tensor would lie below every nonzero tensor, by Kronecker's theorem on dense lines modulo a lattice (with maps of unbounded height one can approximate any residue modulo $p^{cn}\Z^{\fX^n}$), whereas with heights linear in $n$ the relation is monotone for all flattening ranks \cite[Rem.~B.1(c)]{Eto-ITK}, \cite[Lemma~5.2]{OAI-ATG}.

The requirement that every rate $c$ be met is what makes the relation composable: when one comparison is substituted into another, denominators reduce the divisibility of the high error and magnitudes enlarge the low error, and both losses are absorbed by raising the rate of the inner comparison \cite[after Def.~5.1 and Lemma~5.2]{OAI-ATG}.

The two errors differ from the error of a degeneration, which is of higher order in an auxiliary variable and is removed by interpolation \cite{Bini-1980}, so that degeneration does not enlarge the asymptotic relation. The errors of $\pMp p$ are not removed by interpolation, because the base cannot be specialized. The closest analogue in which equality with asymptotic restriction is a theorem is the function field: over $k[t,t^{-1}]$ with $k$ infinite, with the high error in $t\,k[t]$, the low error in $t^{-1}k[t^{-1}]$ and heights measured by exponents of $t$, the two-error relation equals asymptotic restriction over $k$, since Lagrange interpolation at $O(n)$ values $t=\lambda\in k^\times$ extracts the coefficient of $t^0$ \cite[Table~2 and Rem.~B.1(e)]{Eto-ITK}. In $\pMp p$ the role of $t$ is played by $p$, which cannot be specialized to many values, so the interpolation argument has no counterpart: the low error can be made small, but the high error may stay large in absolute value \cite[\S7]{Gehring-MB}. With the real error alone, or with the congruence error alone, one obtains the one-error variants recorded in \cite[Table~2]{Eto-ITK}; asymptotic restriction implies both (the high-error variant for dyadic tensors), and whether at heights $O(n)$ the relation with both errors is strictly larger than the one-error relations is open there.

The height rate $H$ is chosen after the precision rate $c$, and $n$ comes last:
\[\forall\varepsilon>0\ \ \forall c\ge1\ \ \exists H,N\ \ \forall n\ge N\ \ \exists\ \text{a certificate }(m,(M_v)_v,\Ehigh,\Elow)\text{ at the power }n.\]
For each precision rate separately the definition asks for certificates at some height rate, and that rate, like the threshold $N$, may grow with $c$ \cite[\S2]{Gehring-Q47}. The reason that $H$ must be allowed to depend on $c$ is visible already on scalars.

\begin{example}[Scalars; the base determines the certificates]\label{ex:scalar}
Take a nonempty $V$ with one-point alphabets, so that a tensor is a number $a$, written $a\unit1$, and let $S=\unit1$ and $T=3\unit1$. Over $\Q$, $S\restr T$ by the scalar $\frac13$, so $S\asym T$ and hence $S\pM T$ (\cref{prop:asym-in-M}). A certificate at the power $n$ reduces to a dyadic scalar $d$, the sum over the copies of the products of the map entries, and reads $1=d\cdot3^n+\Ehigh+\Elow$.

In base $2$ the scalar $d$ is dyadic, so $d\cdot3^n\ne1$, and the identity holds only up to an error. Two certificates exist at every precision rate $c$. The real one takes $d_n\in2^{-(c+2)n}\Z$ with $|3^{-n}-d_n|\le2^{-(c+2)n}$, so that $\Ehigh=0$ and $|\Elow|=|1-d_n3^n|\le3^n2^{-(c+2)n}\le2^{-cn}$; its height rate is $c+2$, through the denominator. The congruence one takes $d_n'\in\Z$ with $d_n'3^n\equiv1\pmod{2^{cn}}$ and $|d_n'|\le2^{cn-1}$, so that $\Elow=0$ and $\Ehigh=1-d_n'3^n\in2^{cn}\Z$; its height is about $cn$ through the numerator. A third kind mixes the two, as in \cref{ex:matrix} below. In every case the height is of order $cn$, and this is necessary:
\[\text{every certificate in base $2$ at the power $n$ satisfies}\qquad|V|H\ge c-\log_23-\varepsilon-1/n.\]
To see this, write the approximation term as $w\cdot3^n$ with $w=\sum_{i<m}\prod_vM_v(\cdot,i)\in\Z[1/2]$; its reduced denominator is $2^h$ with $h\le|V|Hn$, and $|w|\le m2^{|V|Hn}$.

\emph{Case $h\ge cn$.} Then $h\le|V|Hn$ gives $|V|H\ge c$.

\emph{Case $h<cn$.} Multiply $1=w3^n+\Ehigh+\Elow$ by $2^h$. The integer $2^h(1-\Ehigh)-2^hw3^n$ has absolute value $\le2^{h-cn}<1$, so it is $0$. Since $3^n$ is odd, this forces $h=0$ (if $h\ge1$, the integer $2^hw\cdot3^n$ is odd while $2^h(1-\Ehigh)$ is even), so $w\in\Z$ and $w3^n\equiv1\pmod{2^{cn}}$. Because $w3^n\ne1$, we get $|w|3^n\ge2^{cn}-1$, and $m\le2^{\varepsilon n}$ gives $2^{cn-1}\le3^n2^{\varepsilon n}2^{|V|Hn}$, that is, $|V|H\ge c-\log_23-\varepsilon-1/n$.

In particular, if a single height rate were required to serve all precision rates, not even this pair of restriction-related scalars would be related. The proof shows more: in a certificate for this pair in base $2$, the scalar $w$ either has reduced denominator at least $2^{cn}$ or is an integer with $\Elow=0$; mixing the two errors with a smaller denominator is impossible, and allowing both errors does not lower the height below the smaller of the two single-error requirements.

In base $3$ the scalar $3^{-n}$ lies in $\Z[1/3]$ and has $3$-height $n$, so $d=3^{-n}$ is an exact certificate, $\Ehigh=\Elow=0$, at the height rate $H=1$ for every $c$. The relation $S\pMp pT$ holds in both bases, and \cref{thm:base-indep} says that this is always so; but the certificates that witness it, and the heights they need, depend on the base.
\end{example}

\begin{example}[Matrices; both errors at one entry]\label{ex:matrix}
Let $S=\unit2=\operatorname{diag}(1,1)$ and $T=\operatorname{diag}(1,3)$, matrices on two legs. Then $S\restr T$ by the maps $\operatorname{diag}(1,\frac13)$ and $I$, so $S\pMp pT$ for every base $p$, as in \cref{ex:scalar}; for two legs the arithmetic comparison is the order by rank \cite[\S5.1]{OAI-ATG}. Consider certificates at the power $n=1$, in base $2$ and at the precision rate $c=2$, with one copy of $T$ ($m=1$). A certificate is a pair of $2\times2$ matrices $M_1,M_2$ over $\Z[1/2]$ with $S=M_1TM_2^{\mathsf T}+\Ehigh+\Elow$, where $\Ehigh$ has entries in $4\Z$ and $\Elow$ has entries of absolute value at most $\frac14$. Take $M_1=\operatorname{diag}(1,\frac74)$ and $M_2=I$. Then
\[
M_1TM_2^{\mathsf T}=\operatorname{diag}\big(1,\tfrac{21}4\big),\qquad
\Ehigh=\operatorname{diag}(0,-4),\qquad \Elow=\operatorname{diag}\big(0,-\tfrac14\big),
\]
so that $\frac{21}4-4-\frac14=1$. At the entry $(2,2)$ the residual $R_1=1-\frac{21}4=-\frac{17}4$ is not small, but it lies in $4\Z+[-\frac14,\frac14]$, at distance $\frac14$ from the lattice point $-4$, which is what \eqref{eq:residual} requires, although it lies in neither summand $4\Z$ and $[-\frac14,\frac14]$ alone. \Cref{fig:twoerror}(a) shows the entry. The height is $\htt(\frac74)=2$, so the certificate has $H=2$ at $n=1$; the denominator $4=2^{cn}$ is the smallest that the dichotomy of \cref{ex:scalar} allows at this entry for a certificate with $\Elow\ne0$. Both errors appear here, but neither is needed: $M_1=\operatorname{diag}(1,-1)$ gives $\Ehigh=\operatorname{diag}(0,4)$, $\Elow=0$ and height $0$, and $M_1=\operatorname{diag}(1,\frac14)$ gives $\Ehigh=0$, $\Elow=\operatorname{diag}(0,\frac14)$ and height $2$. In base $3$ the exact restriction $M_1=\operatorname{diag}(1,\frac13)$ is itself a certificate, with $\htp3(\frac13)=1$ and no error, and so is $\operatorname{diag}(1,\frac13)^{\otimes n}$ at every power $n$, at the height rate $H=1$ for every $c$.

These are single certificates at finite parameters. The relation $S\pM T$ asks for certificates for every $c$ and all large $n$, with a height rate depending only on $c$ and $\varepsilon$; here they exist with $H=c$: since $T^{\otimes n}$ and $S^{\otimes n}$ are diagonal in the same basis, one may take $M_2=I$ and $M_1$ diagonal with the entry $d_k$ at a word with $k$ letters $2$, where $d_k\in(-2^{cn-1},2^{cn-1}]$ is an inverse of $3^k$ modulo $2^{cn}$; then $\Ehigh=S^{\otimes n}-M_1T^{\otimes n}$ has entries $1-d_k3^k\in2^{cn}\Z$, $\Elow=0$, and $\htt(d_k)\le cn$.
\end{example}

\subsection{Inclusions}\label{sec:inclusions}

\Cref{tab:relations} lists the relations of this paper. On nonzero integral tensors with $|V|\ge3$ they form the chain
\[\restr\ \subsetneq\ \degen\ \subsetneq\ \asym\ \subseteq\ \pAp p\ =\ \pMp p\ =\ \pBKp Kp,\]
for every integer $p\ge2$ and every number field $K$; the first equality is \cref{thm:itk43}, and the second is \cref{thmC} with \cref{rem:rhe-p-norm}(d) and \cref{thm:field-indep} (for $p=2$ and rational inputs, \cite[Thm.~1]{Gehring-MB}); the sources of the invariances are listed in \cref{tab:invariance}. For two legs every relation in the chain is the rank order \cite[\S5.1]{OAI-ATG}, by a determinant argument. The reverse of ${\asym}\subseteq{\pM}$ is the question of \cref{sec:related}. The inclusion itself is \cite[Prop.~4.12]{Eto-ITK}, where it is proved by a sketch; we give the argument.

\begin{proposition}[{\cite[Prop.~4.12]{Eto-ITK}}]\label{prop:asym-in-M}
Let $V\ne\emptyset$ and let $S,T$ be rational tensors. If $S\asym T$, then $S\pM T$.
\end{proposition}

\begin{proof}
If $T=0$, then $S^{\otimes n}\restr\unit{r_n}\otimes0=0$ forces $S=0$, and $m=0$ with zero errors is a certificate. Let $T\ne0$, fix $y_0$ with $T(y_0)\ne0$ and a leg $v_0$, and let $\varepsilon>0$ and $c\ge1$ be given.

\emph{Block power.} By \cref{def:restr} there are $j\ge1$, an integer $r\le2^{\varepsilon j/3}$ and rational matrices $A_v$ with $S^{\otimes j}=(\bigotimes_vA_v)(\unit r\otimes T^{\otimes j})$.

\emph{Remainder.} For $0\le\rho<j$ and an output word $x$ of length $\rho$, let $E_{x,v}$ be the matrix with a single $1$ in row $x_v$ and column $(y_{0,v})^\rho$, so that $E_xT^{\otimes\rho}=T(y_0)^\rho e_x$ and
\[S^{\otimes\rho}=\sum_xS^{\otimes\rho}(x)\,T(y_0)^{-\rho}E_xT^{\otimes\rho},\]
a restriction of $\unit{D_X^\rho}\otimes T^{\otimes\rho}$, where $D_X=\prod_v|X_v|$ and the scalars are absorbed into the map at the leg $v_0$.

\emph{Exact identity.} Write $n=jt+\rho$ with $0\le\rho<j$. Tensoring $t$ copies of the block identity with the remainder identity writes $S^{\otimes n}$ exactly as $(\bigotimes_vB_v)(\unit m\otimes T^{\otimes n})$ with $m=r^tD_X^\rho$ and rational matrices $B_v$. An entry of $B_v$ is a product of $t$ entries of $A_v$, one entry of some $E_{x,v}$ and, at $v_0$, one scalar $S^{\otimes\rho}(x)T(y_0)^{-\rho}$; if $\kappa\ge1$ bounds the absolute values of the entries of the $A_v$ and of these finitely many scalars, every entry of every $B_v$ has absolute value at most $\kappa^{n+1}$. The constants $j$, $r$ and $\kappa$ depend on $(S,T,\varepsilon)$ only.

\emph{Rounding.} Choose an integer $L\ge c+\varepsilon+\log_2\max(1,\|T\|_1)+2|V|\log_2(\kappa+1)+1$ and replace every entry $b$ of every $B_v$ by some $\tilde b\in2^{-Ln}\Z$ with $|b-\tilde b|\le2^{-Ln}$, which gives matrices $\tilde B_v$ with $\htt(\tilde B_v)\le Hn$ for $H:=L+2\lceil\log_2(\kappa+1)\rceil$. For two products of $|V|$ numbers of absolute value at most $(\kappa+1)^{n+1}$ that differ factorwise by at most $2^{-Ln}$, the products differ by at most $|V|(\kappa+1)^{|V|(n+1)}2^{-Ln}$. Summing over the $m\le2^{\varepsilon n}$ copies and the words $y$, the tensor $\Elow:=S^{\otimes n}-(\bigotimes_v\tilde B_v)(\unit m\otimes T^{\otimes n})$ satisfies
\[|\Elow(x)|\le2^{\varepsilon n}\max(1,\|T\|_1)^n\,|V|(\kappa+1)^{|V|(n+1)}2^{-Ln}\le2^{-cn}\]
for all $n\ge N_1$, with $N_1$ depending on $(|V|,\kappa)$. With $\Ehigh=0$ this is a certificate, and $m=r^tD_X^\rho\le2^{\varepsilon n/3}D_X^{\,j}\le2^{\varepsilon n}$ for $n\ge3j\log_2D_X/(2\varepsilon)$.
\end{proof}

\begin{table}[tbp]
\begin{itktable}
\caption{The comparison relations of this paper, for an integer base $p\ge2$ and a number field $K$ with ring of integers $\OK$; $\mathfrak a,\mathfrak b$ are nonzero proper ideals of $\OK$. Here $n$ is the tensor power, $m$ the number of copies of $T^{\otimes n}$, $H$ the height rate and $c$ the precision rate; the maps are the local maps of the certificate. All error conditions are required for every rate $c$ (for $\pAp p$ and $\pAK Kp$: every $C$ and every $\theta$). The relations with $p=2$ are those of the sources named in the last column.}
\label{tab:relations}
\begin{tabularx}{\textwidth}{@{}P{1.25cm}P{2.2cm}P{2.6cm}P{1.5cm}P{2.4cm}LP{2.3cm}@{}}
\toprule
Relation & Name & Local maps & Copies & Congruence error & Real error & Defined in \\
\midrule
$\restr$ & restriction & rational & $1$ & none & none & \cref{def:restr} \\
$\degen$ & degeneration & over $\Q[\epsilon]$ & $1$ & none & higher order in $\epsilon$ & \cref{def:restr} \\
$\asym$ & asymptotic restriction & rational & $2^{o(n)}$ & none & none & \cref{def:restr} \\
$\pMp p$ & two-error modular preorder in base $p$ & $\Z[1/p]$, $p$-height $\le Hn$ & $m\le2^{\varepsilon n}$ & in $p^{cn}\Z$ & size $\le p^{-cn}$ & \cref{def:pM}; $p=2$: \ATG, ITK \\
$\pAp p$ & Alp\"oge's relation in base $p$ & sign maps times $p^{-h_j}$ & $J\le e^{\eta n}$ terms & integral tensor, after multiplying the target by $\theta$ & size $\le e^{-Cn}$ & \cref{def:pA}; $p=2$: \ALP, ITK \\
$\pRHEp Kp$ & $\OK[1/p]$-comparison in base $p$ & $\OK[1/p]$, house $\le p^{Hn}$, denominator dividing $p^{Hn}$ & $m\le2^{\varepsilon n}$ & in $p^{\lceil cn\rceil}\OK$ & house $\le p^{-cn}$ & \cref{def:rhe}; $p=2$: \RHE \\
$\pBKp Kp$ & blocked comparison in base $p$ & as $\pRHEp Kp$, on blocks from a finite catalogue & $m\le2^{\varepsilon n}$ & as $\pRHEp Kp$ & as $\pRHEp Kp$ & \cref{def:blocked}; $p=2$: \ADL, \cite{Gehring-MB} \\
$\pIdeal$ & comparison for a pair of ideals & entries in $\mathfrak b^{-Hn}$, house $\le2^{Hn}$ & $m\le2^{\varepsilon n}$ & in $\mathfrak a^{\lceil cn\rceil}$ & house $\le2^{-cn}$ & \cref{def:ideal} \\
$\pAK Kp$ & Alp\"oge's relation over $\OK$ in base $p$ & $K$-sign maps (entries in $\{0,\pm e_\iota\}$) times $p^{-h_j}$ & $J\le e^{\eta n}$ terms & $\OK$-tensor, after multiplying the target by $\theta$ & house $\le e^{-Cn}$ & \cref{def:pA-K} \\
\bottomrule
\end{tabularx}
\end{itktable}
\end{table}

The next example compares two $2\times2\times2$ tensors. For three legs the alphabets $X_1,X_2,X_3$ index the three directions of a box, and a tensor can be displayed by its \emph{slices}, the matrices $T(i,\cdot,\cdot)$ indexed by $X_2\times X_3$ for each $i\in X_1$; the three single-leg flattening ranks are the ranks of the three matrices obtained by grouping two legs into one, and the first of them is the dimension of the span of the slices.

\begin{example}[$W$ versus $\unit2$; Gehring]\label{ex:W}
The unit tensor $\unit2=e_{000}+e_{111}$ has the slices $\operatorname{diag}(1,0)$ and $\operatorname{diag}(0,1)$, and the tensor $W=e_{100}+e_{010}+e_{001}$ has the slices $\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ and $\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$. Both are symmetric under permutations of the legs, and both have flattening ranks $(2,2,2)$, since the two slices along each leg are linearly independent; so no flattening rank separates them. The pencils of slices do: for $\unit2$ the pencil $s\operatorname{diag}(1,0)+t\operatorname{diag}(0,1)$ has determinant $st$, for $W$ the pencil $\left(\begin{smallmatrix}t&s\\s&0\end{smallmatrix}\right)$ has determinant $-s^2$, and its rank-one members are the multiples of $\left(\begin{smallmatrix}1&0\\0&0\end{smallmatrix}\right)$, which span one line; a decomposition $W=\sum_{i\le2}a_i\otimes b_i\otimes c_i$ would make the span of the two slices equal to the span of the rank-one matrices $b_ic_i^{\mathsf T}$, so $W$ has rank $3$ and $W\not\restr\unit2$.

Nevertheless $W\asym\unit2$, but $\unit2\not\pM W$ \cite[Lemma~4]{Gehring-Q47}. For $W\asym\unit2$, the tensor $P(z)=(e_0+ze_1)^{\otimes3}-e_0^{\otimes3}$ is a restriction of $\unit2$ for each rational $z$, and its lowest coefficient is $zW$. By interpolation at $3n+1$ points, $W^{\otimes n}$ is a sum of $3n+1$ restrictions of $\unit2^{\otimes n}$; this is the degeneration $W\degen\unit2$ followed by Bini's interpolation. For $\unit2\not\pM W$, Gehring's ``simultaneous types'' lemma \cite[Lemma~3]{Gehring-Q47} shows that $\unit m\pM Y$ forces, for each $\delta>0$ and large $n$, a triple of words $(u_1,u_2,u_3)$ in the support of $Y^{\otimes n}$ whose type classes all have size $\ge m^ne^{-\delta n}$. In $W^{\otimes n}$ a supported triple has exactly $n$ ones in total. So some $u_i$ has at most $n/3$ ones, and its type class has size at most $(3/2^{2/3})^n$, which is smaller than $2^ne^{-\delta n}$ for $\delta<\ln(2^{5/3}/3)$.

The quantum functionals of \cite{CVZ-2018} separate the pair for asymptotic restriction: the uniform one takes the value $2^{h(1/3)}<2$ on $W$ ($h$ the binary entropy), which is also the asymptotic subrank $\widetilde Q(W)$ \cite[Cor.~5.10]{CVZ-2018}, so $\unit2\not\asym W$. Gehring's counting argument on type classes proves $\unit2\not\pM W$ directly from the two error conditions, and by \cref{prop:asym-in-M} this gives $\unit2\not\asym W$ again. By \cref{thm:base-indep}, $W\pMp p\unit2$ and $\unit2\not\pMp pW$ hold in every base $p$.
\end{example}

\subsection{The comparison problem in Strassen's dual form}\label{sec:dual}

Call a spectral point \emph{modular} if it is monotone for $\pM$. Arithmetic tensor geometry proves a duality for these points: on at least two legs, $S\pM T$ holds if and only if $\varphi(S)\le\varphi(T)$ for every modular spectral point $\varphi$ \cite[Lemma~5.3]{OAI-ATG}. The modular spectral points form a subset of $\Spec(V)$. Asymptotic restriction implies $\pM$ (\cref{prop:asym-in-M}), so ${\asym}\subseteq{\pM}$, and by Strassen's duality equality holds exactly when this subset is all of $\Spec(V)$; the modular duality is not needed for this.

\begin{proposition}[{\cite[discussion after Question~4.13]{Eto-ITK}}]\label{prop:spec}
For $|V|\ge2$ the following are equivalent: \textup{(i)} ${\pM}={\asym}$ on rational tensors on $V$; \textup{(ii)} every $\varphi\in\Spec(V)$ is $\pM$-monotone.
\end{proposition}

\begin{proof}
For (i)$\Rightarrow$(ii), spectral points are $\asym$-monotone. For (ii)$\Rightarrow$(i), the inclusion ${\asym}\subseteq{\pM}$ is \cref{prop:asym-in-M}, which includes the case $T=0$; conversely, if $S\pM T$ then $\varphi(S)\le\varphi(T)$ for all $\varphi$, so $S\asym T$ by \cref{thm:duality}.
\end{proof}

A positive answer to the question would make every spectral point detectable by finite-precision certificates, congruences modulo $2^{cn}$ together with real approximations to $2^{-cn}$, and would make arithmetic obstructions complete for $\asym$: every non-relation $S\not\asym T$ would have a witness $(\varepsilon,c)$ for which no height rate $H$ admits certificates for all large $n$, and arguments against the two errors like the one in \cref{ex:W} would prove non-relations of $\asym$. Conversely, a separating pair would exhibit, by \cref{prop:spec}, a spectral point that is not $\pM$-monotone, hence one that is not a flattening rank. By \cref{thmA} and \cref{cor:flat}, the set of modular spectral points is the same for every base.

\section{Radix independence over the rationals}\label{sec:radix}

Throughout this section $V\ne\emptyset$, $S\in\Q^{\fX}$, $T\in\Q^{\fY}$, and $p,q\ge2$ are integers, not necessarily prime.

The proof of \cref{thm:base-indep} passes through Alp\"oge's relation $\pA$, whose error is an arbitrary integer tensor plus a real error and in which the base occurs only in the coefficients $p^{-h_j}\in(0,1]$ of the sign maps; its five steps are shown in \cref{fig:proof}. The tensors are first made integral, because the equivalence ${\pMp p}={\pAp p}$ of \cref{thm:itk43} fails without integrality (\cref{thm:itk43}(d)), and the base is changed in the third step only, inside $\pAp p$ (\cref{prop:coeff-base}).

\begin{figure}[tbp]
\centering
\input{figures/style}
\begin{tikzpicture}[fg,
  st/.style={fg box,minimum width=5.3cm,minimum height=1.0cm},
  lbl/.style={font=\footnotesize,inner sep=2pt,align=center},
  num/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=11pt,font=\footnotesize},
  iff/.style={draw=ink,semithick,{Implies}-{Implies},double,double distance=1.6pt}]
  \def\xp{4.95}\def\xq{13.2}
  \foreach \s/\x/\o in {p/\xp/q,q/\xq/p} {
    \node[st] (A\s) at (\x,4.5) {$\alpha S\pAp{\s}\beta T$\\ error lattice $\Z$, coefficients $\s^{-h_j}$};
    \node[st] (I\s) at (\x,2.25) {$\alpha S\pMp{\s}\beta T$\\ error lattice $\s^{cn}\Z$, maps over $\Z[1/\s]$};
    \node[st] (R\s) at (\x,0) {$S\pMp{\s}T$\\ error lattice $\s^{cn}\Z$, maps over $\Z[1/\s]$};
  }
  \node[anchor=west,align=left] at (0,4.5) {integral\\ tensors};
  \node[anchor=west,align=left] at (0,2.25) {integral\\ tensors};
  \node[anchor=west,align=left] at (0,0) {rational\\ tensors};
  \draw[iff] (Rp) -- node[num,left=4pt] {1} node[lbl,right=3pt] {scaling, \cref{lem:scaling}} (Ip);
  \draw[iff] (Ip) -- node[num,left=4pt] {2} node[lbl,right=3pt] {\cref{thm:itk43}} (Ap);
  \draw[iff] (Ap) -- node[num,above=4pt] {3} node[lbl,below=3pt] {change of base\\ \cref{prop:coeff-base}} (Aq);
  \draw[iff] (Aq) -- node[num,right=4pt] {4} node[lbl,left=3pt] {\cref{thm:itk43}} (Iq);
  \draw[iff] (Iq) -- node[num,right=4pt] {5} node[lbl,left=3pt] {scaling, \cref{lem:scaling}} (Rq);
  \draw[draw=fgG,semithick] (Ip) -- coordinate (x) node[lbl,below=5pt] {$p^{cn}\Z\not\subseteq q^{c'n}\Z$} (Iq);
  \draw[draw=ink,thick] ($(x)+(-0.14,-0.14)$) -- ($(x)+(0.14,0.14)$) ($(x)+(-0.14,0.14)$) -- ($(x)+(0.14,-0.14)$);
  \draw[iff,very thick] (Rp) -- node[lbl,below=4pt] {\cref{thm:base-indep}} (Rq);
\end{tikzpicture}%
\caption{The route from base $p$ to base $q$ in the proof of \cref{thm:base-indep}. In $\pMp p$ the high error lies in $p^{cn}\Z$, and for coprime $p,q$ this lattice is contained in no $q^{c'n}\Z$ with $c'\ge1$, so rounding the maps does not, in general, preserve the divisibility condition (crossed line). In Alp\"oge's relation the error lattice is $\Z$ for every base and the base occurs only in the coefficients $p^{-h_j}$, which can be rewritten in base $q$. Here $\alpha,\beta\ge1$ are integers such that $\alpha S$ and $\beta T$ are integral; every double arrow is an equivalence, and the numbers give the order of the five steps. The same route, with $\Z$ replaced by $\OK$ and the sign maps by $K$-sign maps (entries in $\{0,\pm e_\iota\}$), proves \cref{thm:rhe-radix} in \cref{sec:radixK}; there the steps 1 and 5 are not needed, since the inputs are $\OK$-valued.}
\label{fig:proof}
\end{figure}

The local maps of a certificate are written digit by digit, and for a composite base the digit expansion of a $p$-height bound costs one more factor than for a prime.

\begin{lemma}[Base-$p$ digits]\label{lem:digits}
Let $\htp p(a)\le h$ and $h':=\lceil h\log_2p\rceil$. Then $ap^{h'}\in\Z$ and $a=\sum_{t=-h'}^{h}p^ts_t$ with $s_t\in\{-(p-1),\dots,p-1\}$. Hence a matrix of $p$-height $\le h$ is $\sum_tp^tB_t$, where each $B_t$ is a sum of at most $p-1$ sign matrices and the number of positions $t$ is at most $(1+\log_2p)h+2$.
\end{lemma}

\begin{proof}
Let $d$ be the reduced denominator of $a$. For each prime $r\mid p$, $r^{v_r(d)}\le d\le p^h$, so $v_r(d)\le h\log_2p$; hence $d\mid p^{h'}$. Expand the integer $|a|p^{h'}\le p^{h+h'}$ in base $p$.
\end{proof}

For $p=2$, $h'=h$ and this is the binary digit expansion used in \cite[proof of Thm.~4.3]{Eto-ITK}. For $p$ not a prime power the factor $\log_2p$ is needed: $\htp6(\frac14)\le1$, but $6\cdot\frac14\notin\Z$.

\subsection{Alp\"oge's relation}\label{sec:alpoge}

Alp\"oge's Lean development \cite{ALP-LEAN} compares tensors by a relation that looks quite different from \cref{def:pM}; we use it in the form stated in \cite[Def.~4.2]{Eto-ITK}, with the base $2$ of its coefficients replaced by $p$. Instead of two errors it has one, and instead of a fixed tensor it tests every real multiple $\theta S^{\otimes n}$ of the target modulo the integers. In this paper it serves one purpose: its error lattice is $\Z$ for every base.

A \emph{sign map} is a family of matrices with entries in $\{-1,0,1\}$, one for each leg. The relation is parametrized by a \emph{growth class} $\mathsf O$, a set of functions $\R\to\R$ that bounds how fast the threshold $n_0(C)$ may grow with the precision $C$ \cite[\S4.2]{Eto-ITK}: a growth class contains the constants, contains with any two members one that dominates both on $[1,\infty)$, and contains, for every $f\in\mathsf O$ and $A\ge1$, some $h$ with $Af(AC)+AC\le h(C)$ for $C\ge1$. Only the class $\Oall$ of all functions is needed here, and for it the quantifiers read ``for every $\eta>0$ and $C\ge1$ there is $N$ such that for all $n\ge N$''.

\begin{definition}[Alp\"oge's relation in base $p$; {\cite[Def.~4.2]{Eto-ITK}} for $p=2$]\label{def:pA}
Let $\mathsf O$ be a growth class. The relation $S\pO{\mathsf O}^{(p)}T$ holds if for every $\eta>0$ there is $n_0\in\mathsf O$ such that for every real $C\ge1$, every $n\ge n_0(C)$ and every $\theta\in\R$ there are an integer $J\le e^{\eta n}$, sign maps $B_1,\dots,B_J$ with $B_{j,v}\in\{-1,0,1\}^{X_v^n\times Y_v^n}$, exponents $h_1,\dots,h_J\in\N$ and an integral tensor $Z\in\Z^{\fX^n}$ with
\begin{equation}\label{eq:pA}
\Big|\,\theta S^{\otimes n}(x)-\sum_{j=1}^Jp^{-h_j}\Big(\Big(\bigotimes_{v\in V}B_{j,v}\Big)T^{\otimes n}\Big)(x)-Z(x)\Big|\le e^{-Cn}\qquad\text{for all }x.
\end{equation}
The bound $J\le e^{\eta n}$ must hold uniformly in $\theta$. We write $S\pAp pT$ for $S\pO{\Oall}^{(p)}T$, and $\pO{\mathsf O}$, $\pA$ for the case $p=2$.
\end{definition}

Each ingredient of \cref{def:pA} has a counterpart in \cref{def:pM}. The real multiplier $\theta$ carries the precision: the test \eqref{eq:pA} at $\theta=p^{-cn}$, multiplied back by $p^{cn}$, produces a high error $p^{cn}Z$ and a low error of size $p^{cn}e^{-Cn}$, to which the terms with large $h_j$ are added (proof of \cref{thm:itk43}(a)). On integral tensors, testing all real $\theta$ is equivalent to testing $\theta\in\{p^{-kn}:k\in\N\}$ (\cref{thm:itk43}(a),(b)), whereas integer values of $\theta$ alone would make the test empty, since $\theta S^{\otimes n}$ is then integral \cite[Rem.~B.1(a)]{Eto-ITK}.

The sign maps with coefficients $p^{-h_j}$ are the local maps written digit by digit: by \cref{lem:digits} a matrix of $p$-height at most $h$ is $\sum_tp^tB_t$ with $B_t$ sums of sign matrices, so a product of such maps is a sum of sign maps with coefficients $p^{e}$, and the bound $J\le e^{\eta n}$ on the number of terms takes over the role of the height bound. The precision $e^{-Cn}$ and the term count $e^{\eta n}$ do not involve $p$; the base occurs only in the coefficients $p^{-h_j}\in(0,1]$.

The integral tensor $Z$ plays the role of the high error, with the lattice $\Z$ in place of $p^{cn}\Z$. The exponents $h_j$ are natural numbers, so that each coefficient $p^{-h_j}$ is at most $1$; when $T$ is integral, the terms $p^{e}(\bigotimes_vB_v)T^{\otimes n}$ with $e\ge0$ produced by a digit expansion are integral and can be absorbed into $Z$, which is why nothing is lost by $h_j\in\N$ on integral tensors (\cref{thm:itk43}(b)), and \cref{thm:itk43}(d) shows that the integrality of $T$ is needed. We use three elementary facts from \cite[proof of Thm.~4.3]{Eto-ITK}, valid for every base: (E1) a sum of $J$ restrictions of $T^{\otimes n}$ is one restriction of $\unit J\otimes T^{\otimes n}$, and conversely; (E2) scalars can be absorbed into the map on a fixed leg $v_0$; (E3) $|((\bigotimes_vB_v)T^{\otimes n})(x)|\le\|T\|_1^n$ for sign maps $B$.

\begin{theorem}[Equivalence on integral tensors; {\cite[Thm.~4.3]{Eto-ITK}} for $p=2$]\label{thm:itk43}
Let $V\ne\emptyset$ and let $S\in\Q^{\fX}$, $T\in\Q^{\fY}$.
\textup{(a)} For every growth class $\mathsf O$, $S\pO{\mathsf O}^{(p)}T$ implies $S\pMp pT$; no integrality is assumed.
\textup{(b)} If $S$ and $T$ are integral, then $S\pMp pT$ implies $S\pAp pT$; hence ${\pAp p}={\pMp p}$ on integral tensors.
\textup{(c)} The same equivalence holds for $T$ integral and $S\in\Z[1/p]^{\fX}$.
\textup{(d)} The integrality of $T$ cannot be dropped: for $V=\{1,2\}$ with one-point alphabets, $\unit1\pMp p\,p^{-1}\unit1$, but $\unit1\not\pO{\mathsf O}^{(p)}p^{-1}\unit1$ for every $\mathsf O$.
\end{theorem}

\begin{proof}
This is ITK's proof with $2$ replaced by $p$; we indicate the constants.

(a) Given $\varepsilon,c$, take $\eta:=\varepsilon\ln2$, so that $e^{\eta n}=2^{\varepsilon n}$, and let $n_0$ be given by the hypothesis. Put $\beta=\log_p\max(1,\|T\|_1)$, $b=c+1+\varepsilon+\beta$, $C=\max(1,(2c+1)\ln p)$, $H=\lceil c+b\rceil$, and $N=\max(1,\lceil n_0(C)\rceil)$. Apply the hypothesis with $\theta=p^{-cn}$ and multiply by $p^{cn}$. The terms with $h_j>(c+b)n$ contribute at most $p^{-(c+1)n}$ by (E3), using $J\le e^{\eta n}=2^{\varepsilon n}\le p^{\varepsilon n}$, and so does the real error. They form $\Elow$, and $\Ehigh:=p^{cn}Z$. The remaining coefficients $p^{cn-h_j}$ have $p$-height $\le Hn$; absorb them by (E2) and bundle the terms by (E1).

(b) Given $\eta$, put $\varepsilon:=\eta/(2\ln2)$, so that $2^{\varepsilon n}=e^{\eta n/2}$, and $M=\max(1,\|S\|_\infty)$. Given $C$, set $c=\lceil\log_pM+C/\ln p\rceil+1$, take $H,N$ from \eqref{eq:pM}, and let $n_0(C)\ge N$ be such that $cn(p-1)\big((Hn+h'+1)(p-1)\big)^{|V|}\le e^{\eta n/2}$ for all $n\ge n_0(C)$, where $h'=\lceil Hn\log_2p\rceil$. Fix $n$, and then $\theta$. Write $\theta=\lfloor\theta\rfloor+\theta_0$ and truncate $\theta_0$ to $\theta_1=rp^{-cn}$ with $r=\lfloor p^{cn}\theta_0\rfloor$. Then $\theta S^{\otimes n}=\lfloor\theta\rfloor S^{\otimes n}+\theta_1P_n+\theta_1\Ehigh+E$ with $|E|\le2(Mp^{-c})^n\le e^{-Cn}$, where $P_n$ is the approximation term of \eqref{eq:pM}. Here $\theta_1\Ehigh\in\Z$ because $p^{cn}\mid\Ehigh$. Expand $\theta_1$ in base $p$ ($\le cn(p-1)$ terms) and each map block by \cref{lem:digits}. Together with $m\le2^{\varepsilon n}=e^{\eta n/2}$, this writes $\theta_1P_n$ as at most $e^{\eta n}$ terms $p^{e}U$, where each $U$ is a sign restriction of $T^{\otimes n}$ and hence integral. Terms with $e\ge0$ go into $Z$. The term bound does not depend on $\theta$.

(c) If $p^eS$ is integral, then $S\pMp pT\Rightarrow p^eS\pMp pT$ (absorb $p^{en}$ at precision $c+e$). Apply (b), and test $S$ at $\theta$ as $p^eS$ at $p^{-en}\theta$.

(d) For $\pMp p$: $\unit1=p^n\cdot(p^{-1})^n$ exactly, with height $n$. For $\pO{\mathsf O}^{(p)}$: take $\eta=\frac1{10}$, $C=1$, $n\ge\max(n_0(1),3)$; at $\theta=\frac12$ the sign restrictions of $p^{-n}\unit1$ are $0,\pm p^{-n}$, so the approximation sum has absolute value $\le e^{n/10}p^{-n}<\frac14$, and the error is at least $\frac14$.
\end{proof}

\subsection{Changing the base}\label{sec:changebase}

\begin{proposition}[Changing the coefficient base]\label{prop:coeff-base}
For rational $S,T$ and integers $p,q\ge2$: $S\pAp pT\Rightarrow S\pAp qT$. Hence ${\pAp p}={\pAp q}$.
\end{proposition}

\begin{proof}
Let $\eta>0$, and take $n_0$ for $\eta/2$ from the hypothesis. Put $\Gamma=\max(1,\|T\|_1)$ and $L(n,C)=\lceil n(C+1+\eta+\ln\Gamma)/\ln q\rceil$. Let $n_1(C)$ be the least $N$ such that $(L(n,C)+1)(q-1)\le e^{\eta n/2}$ for all $n\ge N$, and set $n_0'(C)=\max(n_0(C+1),n_1(C))$. Fix $n\ge n_0'(C)$ and $\theta$, and apply the hypothesis at precision $C+1$; its error is $\le\frac12e^{-Cn}$. Expand each $p^{-h_j}\in(0,1]$ in base $q$, $p^{-h_j}=\sum_{k\ge0}d_{j,k}q^{-k}$ with $d_{j,k}\in\{0,\dots,q-1\}$, and truncate after $k=L$. The truncated sum repeats the sign map $B_j$ $d_{j,k}$ times with coefficient $q^{-k}$. This is the form required in base $q$, with at most $e^{\eta n/2}(L+1)(q-1)\le e^{\eta n}$ terms. By (E3) the remainder is at most $e^{\eta n/2}q^{-L}\Gamma^n\le e^{-(C+1)n}\le\frac12e^{-Cn}$. The integer tensor $Z$ is unchanged, and the term count does not depend on $\theta$.
\end{proof}

Real approximation of the map entries is harmless in $\pA$ because its error has no divisibility condition; in $\pMp p$ it would leave $\Ehigh\in p^{cn}\Z$ untouched. The exponents $h_j\in\N$ (so that $p^{-h_j}\le1$) are needed: large powers $p^h$ would need unboundedly many base-$q$ digits.

\begin{lemma}[Scaling; {\cite[\S2]{Gehring-MB}} for $p=2$]\label{lem:scaling}
For rational $X,Y$ (possibly $0$) and $a,b\in\Q^\times$: $X\pMp pY\iff aX\pMp p\,bY$.
\end{lemma}

\begin{proof}
Applying the statement to $a^{-1},b^{-1}$ gives the converse, so it suffices to prove two one-sided implications.

\emph{Target side.} Given $\varepsilon,c$, choose $D=c+1+\lceil\log_p\max(1,\|X\|_\infty)\rceil$ and $k$ with $p^k\ge2(1+|a|)$. These depend only on $(c,X,a,p)$, so we may now apply the hypothesis at precision $c+D+k$. Choose $d_n\in p^{-Dn}\Z$ with $|a^n-d_n|\le p^{-Dn}$ and multiply \eqref{eq:pM} by $d_n$. Then $d_n\Ehigh\in p^{(c+k)n}\Z$; the new low error $d_n\Elow+(a^n-d_n)X^{\otimes n}$ is $\le p^{-cn}$; and the height grows by a constant rate.

\emph{Supply side.} Apply the hypothesis $X\pMp pY$ at precision $c+1$, with maps $M_v$, and put $S_n:=(\bigotimes_vM_v)(\unit m\otimes(bY)^{\otimes n})$; then the approximation term of the hypothesis is $b^{-n}S_n$, and $\|S_n\|_\infty\le p^{Fn}$ for some $F$ depending on $H$. Round $b^{-n}$ to $r_n\in p^{-(F+c+1)n}\Z$ and replace $b^{-n}S_n$ by $r_nS_n$, which is the image of $(bY)^{\otimes n}$ under the maps $M_v$ with $r_n$ absorbed at one leg. The difference $(b^{-n}-r_n)S_n$ goes into the low error, and $\Ehigh$ is untouched. The rate $F$ depends on $H$, but it is used only for real approximation, so $c$ never has to be raised after $H$ is known.
\end{proof}

The quantifier order of \cref{def:pM} is used here. Dividing a certificate by an integer $u$ prime to $p$ via an inverse modulo $p^{c''n}$ would need $c''\ge c+|V|H$, while $H$ is chosen after $c''$, so that argument is circular. \Cref{lem:scaling} avoids this.

\begin{theorem}[Radix independence]\label{thm:base-indep}
Let $V\ne\emptyset$, let $S,T$ be rational tensors, and let $p,q\ge2$ be integers. Then
\[S\pMp pT\iff S\pMp qT.\]
All constants depend on $(S,T,\varepsilon,c,p,q)$ only.
\end{theorem}

\begin{proof}
Choose integers $\alpha,\beta\ge1$ with $\alpha S$ and $\beta T$ integral. Then
\begin{multline*}S\pMp pT\overset{\ref{lem:scaling}}{\iff}\alpha S\pMp p\,\beta T\overset{\ref{thm:itk43}\textup{(b)}}{\implies}\alpha S\pAp p\,\beta T\\ \overset{\ref{prop:coeff-base}}{\implies}\alpha S\pAp q\,\beta T\overset{\ref{thm:itk43}\textup{(a)}}{\implies}\alpha S\pMp q\,\beta T\overset{\ref{lem:scaling}}{\iff}S\pMp qT.\end{multline*}
Exchange $p$ and $q$ for the converse.
\end{proof}

\begin{corollary}[Modularity does not depend on the base]\label{cor:flat}
A spectral point is monotone under $\pMp p$ for one integer $p\ge2$ if and only if it is for all $p$; the set of modular spectral points does not depend on the base. The same holds for the monotone functionals of \cite{Eto-ITK} (the flats of its Definitions~3.1 and 4.4) on integral tensors.
\end{corollary}

\begin{corollary}[Composite bases; intersections]\label{cor:primes}
One has ${\pMp D}={\pMp p}$ for all integers $D,p\ge2$, and $\bigcap_{p\text{ prime}}{\pMp p}={\pM}$.
\end{corollary}

Bases can be combined in two ways. Requiring a certificate for each of several bases separately is the intersection in \cref{cor:primes}. Requiring one certificate whose high error is divisible by $p^{cn}$ and by $q^{cn}$ at once, with maps over $\Z[1/pq]$ and low error $\le(pq)^{-cn}$, is the composite-base relation $\pMp{pq}$, since $p^{cn}\Z\cap q^{cn}\Z=(pq)^{cn}\Z$ for coprime $p,q$; it is covered by \cref{thm:base-indep} with $D=pq$. Neither strengthens $\pM$.

\begin{remark}[The relation of {\cite[Lemma~5.4]{OAI-ATG}}]\label{rem:oai}
For a fixed even $D\ge2$, \ATG{} defines $X\preceq_DY$ on integral representatives by its Definition~5.1 with the error scales $D^{cn}$, $D^{-cn}$ and maps with entries in $\Z[1/D]$ of absolute value and denominator $D^{O(n)}$ (``Even radices''). With the definition read for every $D\ge2$ and for rational tensors, $\preceq_D$ is the same relation as $\pMp D$. The preprint \ATG{} defines $\preceq_D$ on integral representatives of tensors on at least two legs; by \cref{lem:scaling} with $p=D$ the choice of the integral representative does not matter, so on rational tensors the two readings agree. For the rest, the copy bound $2^{\varepsilon n}$ versus $e^{\varepsilon n}$ is absorbed by $\forall\varepsilon$, and the height conventions (``denominator divides $D^{Hn}$'' versus ``reduced denominator $\le D^{Hn}$'') by rescaling the height rate by $\lceil\log_2D\rceil$ under $\exists H$ (\cref{lem:digits}; for composite $D$ the rescaling cannot be dropped: $27\mid12^3$ and $27\le12^2$, but $27\nmid12^2$). Hence \cite[Lemma~5.4]{OAI-ATG} is the case of \cref{thm:base-indep} with even $D$ and one direction, ${\pMp D}\subseteq{\pMp2}$.
\end{remark}

\section{Radix independence over number fields}\label{sec:radixK}

Let $K$ be a number field, $d_K=[K:\Q]$, and $\OK$ its ring of integers. For $x\in K$ the \emph{house} $\house x=\max_\sigma|\sigma(x)|$ is the maximum over the complex embeddings $\sigma$ of $K$; for a tensor, take the maximum over the entries. Since each $\sigma$ is a ring homomorphism, the house is submultiplicative and subadditive. A nonzero algebraic integer has house at least $1$, since its norm is a nonzero rational integer, but it may be smaller than $1$ in absolute value at some embeddings, as $\sqrt2-1$ is. Let $\KR:=K\otimes_\Q\R$. The ring $\OK$ is a full lattice in $\KR$; let $\rho_K\ge1$ be an upper bound for its covering radius for the sup norm, so that every $x\in K$ is within house $\rho_K$ of an element of $\OK$. All identities below are identities of $K$-tensors and all bounds are bounds on the house; a decomposition so verified serves all embeddings at once. An $\OK$-tensor is a tensor with entries in $\OK$.

For instance, let $K=\Q(\sqrt2)$, so that $\OK=\Z[\sqrt2]$ and the two embeddings send $a+b\sqrt2$ to $a+b\sqrt2$ and to $a-b\sqrt2$. The unit $\xi=\sqrt2-1$ has absolute value $0.41\ldots$ at the first embedding and $2.41\ldots$ at the second, so $\xi^n$ tends to $0$ at the first place while $\house{\xi^n}=(\sqrt2+1)^n$ grows. A low error required to be small at one place only could therefore be a large algebraic integer at the other; the consequence for the relation is recorded in \cref{rem:notfollow}. This is why \cref{def:rhe} measures the low error by the house, and why every rounding below is performed in the lattice $\OK\subset\KR$ with an error bounded in the house, that is, at all embeddings at once. Here $\KR=\R^2$ with $\OK$ spanned by $(1,1)$ and $(\sqrt2,-\sqrt2)$, and rounding $a$ and $b$ to the nearest integers shows that $\rho_K=(1+\sqrt2)/2$ serves. The base $p$ enters through the ring $\OK[1/p]$ of the maps and the lattice $p^{\lceil cn\rceil}\OK$ of the congruence error; the lattice $\OK$ in which the roundings take place is the same for every base.

Throughout this section and the next, $|V|\ge2$ and $p\ge2$ is an integer, prime or not; the proofs of \cref{sec:alpogeK,sec:changebaseK} use only $V\ne\emptyset$. Fix a leg $v_0\in V$. Fix an integral basis $(e_\iota)_{\iota\le d_K}$ of $\OK$ and its trace-dual basis $(e_\iota^*)$, so that the coordinates $b_\iota(\alpha)=\operatorname{Tr}_{K/\Q}(\alpha e_\iota^*)$ of $\alpha\in\OK$ are rational integers, and put $C_K:=\max\big(1,\max_\iota\sum_\sigma|\sigma(e_\iota^*)|\big)$, so that $|b_\iota(\alpha)|\le C_K\house\alpha$, and $\Gamma_e:=\max(1,\max_\iota\house{e_\iota})$; $C_K$, $\Gamma_e$ and $\rho_K$ are constants of $K$ and the basis. Each embedding $\sigma$ extends $\R$-linearly to an $\R$-algebra homomorphism $\KR\to\C$, and $\house x:=\max_\sigma|\sigma(x)|$ extends the house to $\KR$, where it is a norm, submultiplicative and subadditive, with $\house{\theta x}=|\theta|\house x$ for $\theta\in\R$. For $t\in K^{\fX}$ and $u\in K^{\fY}$ put $\Gamma_t:=\max(1,\house t)$ and $\Gamma_u:=\max(1,\sum_y\house{u(y)})$. Let $F_K:=\{0\}\cup\{\pm e_\iota:\iota\le d_K\}$, a finite subset of $\OK$ depending on $K$ and the integral basis only. A \emph{$K$-sign map} from $\fY^n$ to $\fX^n$ is a family $B=(B_v)_{v\in V}$ of matrices $B_v\in F_K^{X_v^n\times Y_v^n}$; for $K=\Q$ and $e_1=1$ these are the sign maps of \cref{sec:alpoge}.

\subsection{The \texorpdfstring{$\OK[1/p]$}{O\_K[1/p]}-comparison}\label{sec:fielddefs}

\begin{definition}[{The $\OK[1/p]$-comparison in base $p$; for $p=2$, \cite[Defs.~3.30--3.31]{OAI-RHE}}]\label{def:rhe}
For $\OK$-tensors $t,u$ on $|V|\ge2$ legs, $t\pRHEp Kpu$ holds if for all $c,\varepsilon>0$ there are $H,N\in\N$ such that for all $n\ge N$
\begin{equation}\label{eq:rhe}
t^{\otimes n}=\sum_{i<m}\Big(\bigotimes_{v\in V}M_{i,v}\Big)u^{\otimes n}+\Ehigh+\Elow
\end{equation}
with
\begin{align*}
m\le2^{\varepsilon n}&\qquad\text{(terms)},\\
M_{i,v}\in\OK[1/p]^{X_v^n\times Y_v^n},\ \ p^{Hn}M_{i,v}\ \OK\text{-integral},\ \ \house{M_{i,v}}\le p^{Hn}&\qquad\text{(local maps)},\\
\Ehigh(x)\in p^{\lceil cn\rceil}\OK,\ \ \house{\Elow(x)}\le p^{-cn}\ \text{ for all }x&\qquad\text{(high and low error)}.
\end{align*}
One decomposition must serve all embeddings simultaneously. We write $\pRHE K$ for $\pRHEp K2$, the comparison of \RHE.
\end{definition}

By (E1) the sum of $m$ product images is one restriction of $\unit m\otimes u^{\otimes n}$, so \eqref{eq:rhe} has the shape of \eqref{eq:pM}.

\begin{remark}[Normalizations]\label{rem:rhe-p-norm}
(a) A certificate for $\lceil c\rceil$ is one for $c$, since $p^{\lceil c\rceil n}\OK\subseteq p^{\lceil cn\rceil}\OK$ and $p^{-\lceil c\rceil n}\le p^{-cn}$; so $c$ may be taken in $\N$, and then $p^{\lceil cn\rceil}=p^{cn}$. (b) As in \cref{rem:dep}, the scales $2^{\varepsilon n}$, $p^{Hn}$ and $p^{-cn}$ may be replaced by $e^{\varepsilon n}$, $2^{Hn}$ and $2^{-cn}$ without changing the relation; the ring $\OK[1/p]$ and the lattice $p^{\lceil cn\rceil}\OK$ cannot. (c) The condition ``$p^{Hn}M$ is $\OK$-integral'' on the denominators is the convention of \cite[Def.~3.30]{OAI-RHE}. Two other readings define the same relation. Let $M$ have entries in $\OK[1/p]$, let $\mathfrak d(M):=\{a\in\OK:aM\text{ is }\OK\text{-integral}\}$ be its denominator ideal, and put $\widehat H:=\lceil H\log_2p\rceil$. If $p^{Hn}M$ is $\OK$-integral, then $DM$ is $\OK$-integral for $D=p^{Hn}$, and $p^{Hn}\OK\subseteq\mathfrak d(M)$ gives, for the norm of the ideal, $N(\mathfrak d(M))\le p^{Hd_Kn}$. Conversely, if $DM$ is $\OK$-integral for a positive integer $D\le p^{Hn}$, or if $N(\mathfrak d(M))\le p^{Hn}$, then $p^{\widehat Hn}M$ is $\OK$-integral. In the first case this is the argument of \cref{lem:digits}, applied to the positive generator of $\mathfrak d(M)\cap\Z$. Applied to each entry separately, the same argument covers the entrywise reading, in which every entry of $M$ has reduced denominator at most $p^{Hn}$, as in \cref{def:pM}, and for which a single $D$ of that size need not exist. In the second, $\mathfrak d(M)$ contains a power of $p$, so $\mathfrak d(M)=\prod_{\mathfrak P\mid p}\mathfrak P^{a_{\mathfrak P}}$; as $N(\mathfrak P)\ge2$, one has $a_{\mathfrak P}\le Hn\log_2p\le e_{\mathfrak P}\widehat Hn$, where $e_{\mathfrak P}:=v_{\mathfrak P}(p)\ge1$, and hence $p^{\widehat Hn}\OK\subseteq\mathfrak d(M)$. The house condition is unchanged, and $\widehat H$ and $Hd_K$ are at least $H$. The return direction costs $\log_2p$ and not $d_K$: for $K=\Q$, $p=6$ and $M=2^{-2n}$ the norm of $\mathfrak d(M)$ is $4^n\le6^n$, but $6^nM\notin\Z$. (d) For $K=\Q$ and integral tensors, \cref{def:rhe} differs from \cref{def:pM} only by (a)--(c) and by (E1), which bundles the $m$ terms into one restriction of $\unit m\otimes T^{\otimes n}$. Hence ${\pRHEp\Q p}={\pMp p}$ on integral tensors, and \cref{thm:rhe-radix} below contains \cref{thm:base-indep} on integral tensors with at least two legs; \cref{lem:scaling} recovers the rational case, and the one-leg case of \cref{thm:base-indep} is not covered by \cref{thm:rhe-radix}.
\end{remark}

\subsection{Scaling over \texorpdfstring{$K$}{K}}\label{sec:scalingK}

\begin{lemma}[Scaling over $K$; for $p=2$, {\cite[\S3.2.1.3]{OAI-RHE}}, {\cite[Lemma~A.3]{OAI-ADL}}, {\cite[Lemma~17.9]{Kwok-IT}}, and {\cite[\S2]{Gehring-MB}} for $K=\Q$]\label{lem:scaling-K}
Let $a,b\in K^\times$ and let $t,u$ be $\OK$-tensors such that $at$ and $bu$ are $\OK$-tensors. Then $t\pRHEp Kpu\iff at\pRHEp Kp\,bu$.
\end{lemma}

\begin{proof}
This is \cref{lem:scaling} with lattice rounding in place of rounding in $\Z$; by \cref{rem:rhe-p-norm}(a) we may assume $c\in\N$. On the target side, request extra precision $D+k$ first, with $p^D\ge\rho_K\Gamma_tp^{c+1}$ and $p^k\ge2\rho_K(1+\house a)$. Then choose $\lambda_n\in p^{-Dn}\OK$ with $\house{a^n-\lambda_n}\le\rho_Kp^{-Dn}$; this is possible because $\OK$ is a full lattice. Multiply the certificate by $\lambda_n$; the high error stays in $p^{cn}\OK$, and $a^nt^{\otimes n}-\lambda_nt^{\otimes n}$ has house $\le\rho_Kp^{-Dn}\Gamma_t^{\,n}\le p^{-cn-1}$. On the supply side, round $b^{-n}$ in $p^{-(F+c+2+\lceil\log_p\rho_K\rceil)n}\OK$; only the low error changes.
\end{proof}

\Cref{lem:scaling-K} also follows from exact restriction and transitivity (\cref{thm:preorder}), since $t$ and $at$ are exact restrictions of each other.

\subsection{Alp\"oge's relation over \texorpdfstring{$\OK$}{O\_K}}\label{sec:alpogeK}

The proof of \cref{thm:rhe-radix} follows the route of \cref{sec:radix} (\cref{fig:proof}) over $\OK$: it passes through an Alp\"oge-type relation whose error lattice is $\OK$ for every base and in which the base enters only through the coefficients $p^{-h}$. The dictionary is $\Z\to\OK$, absolute value $\to$ house, sign maps $\to$ $K$-sign maps with entries in $\{0,\pm e_\iota\}$, and \cref{lem:digits} $\to$ \cref{lem:EK}; no scaling lemma is needed, since the inputs are $\OK$-valued.

\begin{definition}[Alp\"oge's relation over $\OK$ in base $p$]\label{def:pA-K}
Let $\mathsf O$ be a growth class (\cref{sec:alpoge}) and $t\in K^{\fX}$, $u\in K^{\fY}$. The relation $t\pO{\mathsf O,K}^{(p)}u$ holds if for every $\eta>0$ there is $n_0\in\mathsf O$ such that for every real $C\ge1$, every $n\ge n_0(C)$ and every $\theta\in\R$ there are an integer $J\le e^{\eta n}$, $K$-sign maps $B_1,\dots,B_J$ from $\fY^n$ to $\fX^n$, exponents $h_1,\dots,h_J\in\N$ and an $\OK$-tensor $Z\in\OK^{\fX^n}$ with
\begin{equation}\label{eq:pA-K}
\dhouse{\,\theta\,t^{\otimes n}(x)-\sum_{j=1}^Jp^{-h_j}\Big(\Big(\bigotimes_{v\in V}B_{j,v}\Big)u^{\otimes n}\Big)(x)-Z(x)\,}\le e^{-Cn}\qquad\text{for all }x.
\end{equation}
The expression inside the house lies in $\KR$. The bound $J\le e^{\eta n}$ and the threshold $n_0(C)$ must not depend on $\theta$. We write $\pAK Kp$ for $\mathsf O=\Oall$, where the quantifiers read ``for every $\eta>0$ and $C\ge1$ there is $N$ such that for all $n\ge N$ and all $\theta\in\R$''.
\end{definition}

For $K=\Q$ this is \cref{def:pA}. The error lattice is $\OK$ for every base, and the base enters only through the coefficients $p^{-h_j}\in(0,1]$. The multiplier $\theta$ acts on $\KR$ diagonally.

\begin{lemma}[Scalars, size and digits over $\OK$]\label{lem:EK}
Let $B=(B_v)_v$ be a $K$-sign map from $\fY^n$ to $\fX^n$ and $u\in K^{\fY}$.
\textup{(E2$_K$)} For $\lambda\in\KR$, $\lambda(\bigotimes_vB_v)u^{\otimes n}=(\bigotimes_vB'_v)u^{\otimes n}$ with $B'_{v_0}=\lambda B_{v_0}$ and $B'_v=B_v$ for $v\ne v_0$.
\textup{(E3$_K$)} The bound $\house{((\bigotimes_vB_v)u^{\otimes n})(x)}\le\Gamma_e^{\,|V|}\Gamma_u^{\,n}$ holds for all $x$, and the same bound holds for any $\OK$-matrices $B_v$ whose entries have house at most $\Gamma_e$, such as the coordinate and permutation matrices of \cref{thm:rhe-blocked-p}; if $u$ is an $\OK$-tensor, then $(\bigotimes_vB_v)u^{\otimes n}$ is an $\OK$-tensor.
\textup{(E4$_K$)} Let $M$ be a matrix with entries in $\OK[1/p]$ such that $p^{h_0}M$ is $\OK$-integral and $\house M\le p^{h}$, where $h_0,h\in\N$, and put $\kappa:=\lfloor h_0+h+\log_pC_K\rfloor+1$. Then
\[M=\sum_{\iota\le d_K}\ \sum_{k=0}^{\kappa-1}\ \sum_{l=1}^{p-1}p^{\,k-h_0}\,e_\iota\,S_{\iota,k,l}\]
with sign matrices $S_{\iota,k,l}$. So $M$ is a sum of at most $d_K(p-1)\kappa$ matrices $p^{e}e_\iota S$ with $S$ a sign matrix and $e\in\Z$, $e\ge-h_0$, and each $e_\iota S$ has entries in $F_K$.
\end{lemma}

\begin{proof}
(E2$_K$) is the multilinearity of the restriction in the leg $v_0$. For (E3$_K$), the entry is $\sum_y\prod_vB_v(x_v,y_v)\,u^{\otimes n}(y)$; each factor $B_v(x_v,y_v)$ has house at most $\Gamma_e$, which is all that is used, so the summand has house at most $\Gamma_e^{\,|V|}\prod_{k\le n}\house{u(y^{(k)})}$ for $y=(y^{(1)},\dots,y^{(n)})$, and summing over $y$ gives $\Gamma_e^{\,|V|}(\sum_y\house{u(y)})^n\le\Gamma_e^{\,|V|}\Gamma_u^{\,n}$; integrality is preserved by sums and products. For (E4$_K$), every entry is $\alpha/p^{h_0}$ with $\alpha\in\OK$ and $\house\alpha\le p^{h_0+h}$, so $\alpha=\sum_\iota b_\iota(\alpha)e_\iota$ with $b_\iota(\alpha)\in\Z$ and $|b_\iota(\alpha)|\le C_Kp^{h_0+h}<p^{\kappa}$. Write $|b_\iota(\alpha)|=\sum_{k<\kappa}\beta_kp^k$ in base $p$ with digits $\beta_k\in\{0,\dots,p-1\}$ and put $S_{\iota,k,l}(x,y):=\operatorname{sgn}(b_\iota(\alpha))\,[\beta_k\ge l]$. Then $\sum_{l=1}^{p-1}S_{\iota,k,l}(x,y)=\operatorname{sgn}(b_\iota(\alpha))\beta_k$, and summing $p^{k-h_0}e_\iota$ times this over $\iota$ and $k$ returns $\alpha/p^{h_0}$.
\end{proof}

For $K=\Q$, where $d_K=C_K=\Gamma_e=1$, (E3$_K$) is (E3) and (E4$_K$) is the digit expansion of \cref{lem:digits} with the divisibility already given.

\subsection{Changing the base}\label{sec:changebaseK}

\begin{lemma}[From $\pRHEp Kp$ to $\pAK Kp$]\label{lem:rhe-to-A}
Let $t,u$ be $\OK$-tensors on $|V|\ge2$ legs with $t\pRHEp Kpu$. Then $t\pAK Kpu$.
\end{lemma}

\begin{proof}
This is the proof of \cref{thm:itk43}(b) over $\OK$.

\emph{Parameters.} Let $\eta>0$ be given and put $\varepsilon:=\eta/(2\ln2)$, so that $2^{\varepsilon n}=e^{\eta n/2}$. Let $C\ge1$ be given and put
\[c:=\lceil\log_p\Gamma_t+C/\ln p\rceil+1\in\N,\qquad\text{so that}\qquad p^{-c}\Gamma_t\le p^{-1}e^{-C}\le\tfrac12e^{-C}.\]
Apply \cref{def:rhe} at $(c,\varepsilon)$; since $c\in\N$, $p^{\lceil cn\rceil}=p^{cn}$. This gives $H$ and $N$. Put $\kappa_n:=\lfloor2Hn+\log_pC_K\rfloor+1$ and $D_n:=d_K(p-1)\kappa_n$, the number of digit matrices of a local map in (E4$_K$) with $h_0=h=Hn$, and let $n_1\ge\max(N,1)$ be such that
\begin{equation}\label{eq:rheA-count}
e^{\eta n/2}\cdot cn(p-1)\cdot D_n^{\,|V|}\le e^{\eta n}\qquad\text{for all }n\ge n_1;
\end{equation}
it exists because the left side is $e^{\eta n/2}$ times a polynomial in $n$ whose coefficients depend on $(c,H,p,d_K,C_K,|V|)$ only. Set $n_0(C):=n_1$. The order is $\eta\to\varepsilon$; $C\to c\to(H,N)\to n_1$; then $n\ge n_1$; then $\theta$. Neither the term bound nor the threshold depends on $\theta$.

\emph{Splitting the multiplier.} Fix $n\ge n_0(C)$ and $\theta\in\R$, take the decomposition \eqref{eq:rhe} at this $n$ and write $P_n:=\sum_{i<m}(\bigotimes_vM_{i,v})u^{\otimes n}$. Write $\theta=\lfloor\theta\rfloor+\theta_0$ with $\theta_0\in[0,1)$ and $\theta_1:=rp^{-cn}$ with $r:=\lfloor p^{cn}\theta_0\rfloor\in\{0,\dots,p^{cn}-1\}$, so that $0\le\theta_0-\theta_1<p^{-cn}$. Then
\[\theta\,t^{\otimes n}=\underbrace{\lfloor\theta\rfloor t^{\otimes n}}_{Z_1}+\underbrace{\theta_1\Ehigh}_{Z_2}+\theta_1P_n+\underbrace{\theta_1\Elow+(\theta_0-\theta_1)t^{\otimes n}}_{E}.\]
Here $Z_1$ is an $\OK$-tensor because $t$ is one and $\lfloor\theta\rfloor\in\Z$; this is where the integrality of $t$ is used. And $Z_2$ is an $\OK$-tensor because $\Ehigh(x)\in p^{cn}\OK$ and $\theta_1=r/p^{cn}$ with $r\in\Z$, so $\theta_1\Ehigh(x)\in r\OK\subseteq\OK$; this is where $c\in\N$ is used. The error satisfies
\[\house{E(x)}\le\theta_1\house{\Elow(x)}+(\theta_0-\theta_1)\house{t^{\otimes n}(x)}\le p^{-cn}+p^{-cn}\Gamma_t^{\,n}\le2(p^{-c}\Gamma_t)^n\le2^{1-n}e^{-Cn}\le e^{-Cn}.\]

\emph{Digits.} Writing $r=\sum_{k<cn}r_kp^k$ with $r_k\in\{0,\dots,p-1\}$ gives $\theta_1=\sum_{k<cn}\sum_{l\le r_k}p^{k-cn}$, a sum of at most $cn(p-1)$ powers $p^{k-cn}$ with exponents in $[-cn,-1]$. By \cref{def:rhe}, $p^{Hn}M_{i,v}$ is $\OK$-integral and $\house{M_{i,v}}\le p^{Hn}$, so (E4$_K$) with $h_0=h=Hn$ writes
\[M_{i,v}=\sum_{a\in\mathcal A}p^{\,k_a-Hn}\,e_{\iota_a}S_{i,v,a},\qquad|\mathcal A|=D_n,\quad k_a\in\{0,\dots,\kappa_n-1\},\]
with sign matrices $S_{i,v,a}$. Hence
\[\Big(\bigotimes_vM_{i,v}\Big)u^{\otimes n}=\sum_{(a_v)_v\in\mathcal A^V}p^{\sum_vk_{a_v}-|V|Hn}\Big(\bigotimes_ve_{\iota_{a_v}}S_{i,v,a_v}\Big)u^{\otimes n},\]
and each $(e_{\iota_{a_v}}S_{i,v,a_v})_v$ is a $K$-sign map. Multiplying by the digits of $\theta_1$,
\[\theta_1P_n=\sum_{i<m}\ \sum_{k<cn,\ l\le r_k}\ \sum_{(a_v)\in\mathcal A^V}p^{\,e}\Big(\bigotimes_vB_v\Big)u^{\otimes n},\qquad e:=k-cn+\sum_vk_{a_v}-|V|Hn\in\Z,\]
with at most $m\cdot cn(p-1)\cdot D_n^{|V|}\le e^{\eta n/2}cn(p-1)D_n^{|V|}\le e^{\eta n}$ terms, by \eqref{eq:rheA-count}.

\emph{Sorting by the exponent.} A term with $e\ge0$ is $p^{e}$ times an $\OK$-tensor by (E3$_K$); this is where the integrality of $u$ is used. Their sum is an $\OK$-tensor $Z_3$. A term with $e<0$ has the form $p^{-h}(\bigotimes_vB_v)u^{\otimes n}$ with $h:=-e\in\N$, as required in \eqref{eq:pA-K}. With $Z:=Z_1+Z_2+Z_3$,
\[\theta\,t^{\otimes n}-\sum_{j\le J}p^{-h_j}\Big(\bigotimes_vB_{j,v}\Big)u^{\otimes n}-Z=E,\qquad\house{E(x)}\le e^{-Cn},\qquad J\le e^{\eta n}.\]
For composite $p$ no analogue of \cref{lem:digits} is needed, since the divisibility of $p^{Hn}M_{i,v}$ is part of \cref{def:rhe}.
\end{proof}

\begin{lemma}[From $\pO{\mathsf O,K}^{(p)}$ to $\pRHEp Kp$]\label{lem:A-to-rhe}
Let $\mathsf O$ be a growth class, $|V|\ge2$, and $t\in K^{\fX}$, $u\in K^{\fY}$ with $t\pO{\mathsf O,K}^{(p)}u$. Then the decompositions of \cref{def:rhe} exist for $t,u$; if $t,u$ are $\OK$-tensors, then $t\pRHEp Kpu$. No integrality is used.
\end{lemma}

\begin{proof}
This is the proof of \cref{thm:itk43}(a) over $\OK$. By \cref{rem:rhe-p-norm}(a) let $c\in\N$ and $\varepsilon>0$ be given. Put $\eta:=\varepsilon\ln2$, so that $e^{\eta n}=2^{\varepsilon n}$, and take $n_0\in\mathsf O$ from the hypothesis. Put
\[b:=c+1+\varepsilon+\log_p\Gamma_u+|V|\log_p\Gamma_e,\qquad C:=\max\big(1,(2c+1)\ln p\big),\]
\[H:=c+\lceil b\rceil+1,\qquad N:=\max\big(\lceil n_0(C)\rceil,\lceil\log_p\Gamma_e\rceil,1\big),\]
in the order $(c,\varepsilon)\to\eta\to n_0\to(b,C,H,N)\to n$. For $n\ge N$ apply \eqref{eq:pA-K} with $\theta:=p^{-cn}$, the only value of $\theta$ that is used, and multiply by $p^{cn}$:
\[t^{\otimes n}=\sum_{j\le J}p^{\,cn-h_j}\Big(\bigotimes_vB_{j,v}\Big)u^{\otimes n}+p^{cn}Z+p^{cn}E,\qquad\house{p^{cn}E(x)}\le p^{cn}e^{-Cn}\le p^{-(c+1)n}.\]
The terms with $h_j>(c+b)n$ have coefficients below $p^{-bn}$; by (E3$_K$) and $J\le2^{\varepsilon n}\le p^{\varepsilon n}$ their sum has house at most
\[p^{\varepsilon n}p^{-bn}\Gamma_e^{\,|V|}\Gamma_u^{\,n}\le p^{(\varepsilon-b+|V|\log_p\Gamma_e+\log_p\Gamma_u)n}=p^{-(c+1)n}\qquad(n\ge1).\]
Let $\Elow$ be $p^{cn}E$ plus this tail, so that $\house{\Elow(x)}\le2p^{-(c+1)n}\le p^{-cn}$, and $\Ehigh:=p^{cn}Z$, with entries in $p^{cn}\OK=p^{\lceil cn\rceil}\OK$. For the remaining terms, $0\le h_j\le(c+b)n$, put $\lambda_j:=p^{cn-h_j}\in\Q$; then $p^{\lceil b\rceil n}\lambda_j\in\Z$ and $|\lambda_j|\le p^{cn}$. By (E2$_K$) absorb $\lambda_j$ into the map at $v_0$: $M_{j,v_0}:=\lambda_jB_{j,v_0}$ and $M_{j,v}:=B_{j,v}$ for $v\ne v_0$. Then $p^{Hn}M_{j,v}$ is $\OK$-integral for all $v$, since the entries of the $B_{j,v}$ lie in $F_K\subset\OK$ and $H\ge\lceil b\rceil$, and $\house{M_{j,v_0}}\le p^{cn}\Gamma_e\le p^{(c+1)n}\le p^{Hn}$, $\house{M_{j,v}}\le\Gamma_e\le p^{Hn}$ for $n\ge\log_p\Gamma_e$. The number of terms is at most $J\le2^{\varepsilon n}$. This is a decomposition as in \cref{def:rhe}; the denominator condition is verified directly, so composite $p$ needs no further argument.
\end{proof}

\begin{lemma}[Changing the base inside $\pAK Kp$]\label{lem:coeff-base-K}
For $t\in K^{\fX}$, $u\in K^{\fY}$ and integers $p,q\ge2$: $t\pAK Kpu\Rightarrow t\pAK Kqu$. Hence ${\pAK Kp}={\pAK Kq}$. No integrality is used, and neither $Z$ nor the $K$-sign maps are changed.
\end{lemma}

\begin{proof}
The proof of \cref{prop:coeff-base} applies with (E3) replaced by (E3$_K$): the bound on the discarded part acquires the factor $\Gamma_e^{\,|V|}$, which is absorbed by putting $L(n,C):=\lceil n(C+1+\eta+\ln\Gamma_u+|V|\ln\Gamma_e)/\ln q\rceil$; $Z$ and the $K$-sign maps are unchanged, and the term bound and the threshold do not depend on $\theta$.
\end{proof}

\begin{theorem}[Radix independence over number fields]\label{thm:rhe-radix}
Let $K$ be a number field, $|V|\ge2$, let $t,u$ be $\OK$-tensors on $V$, and let $p,q\ge2$ be integers, prime or not. Then
\[t\pRHEp Kpu\iff t\pRHEp Kqu,\]
and both are equivalent to $t\pAK Kpu$. Hence ${\pRHEp Kp}={\pRHE K}$ on $\OK$-tensors for every integer $p\ge2$, $\bigcap_{p\text{ prime}}{\pRHEp Kp}={\pRHE K}$, and a functional on $\OK$-tensors is monotone for $\pRHEp Kp$ for one $p$ exactly when it is for all $p$.
\end{theorem}

\begin{proof}
By \cref{lem:rhe-to-A}, $t\pRHEp Kpu$ implies $t\pAK Kpu$, which implies $t\pAK Kqu$ by \cref{lem:coeff-base-K}, which implies $t\pRHEp Kqu$ by \cref{lem:A-to-rhe} with $\mathsf O=\Oall$. Exchange $p$ and $q$ for the converse. Only \cref{lem:rhe-to-A} uses that $t,u$ are $\OK$-tensors (\cref{rem:rhe-radix-int}).
\end{proof}

Since $\pRHEp Kp$ does not involve an integral basis, \cref{thm:rhe-radix} shows that $\pAK Kp$ on $\OK$-tensors does not depend on the basis $(e_\iota)$.

\begin{remark}[Integrality cannot be dropped]\label{rem:rhe-radix-int}
Read \cref{def:rhe} for $\OK[1/p]$-valued $u$. For $V=\{1,2\}$ with one-point alphabets, $t=\unit1$ and $u=p^{-1}\unit1$, one has $t^{\otimes n}=p^n\cdot u^{\otimes n}$ exactly, with the maps $p^n$ and $1$, so the decomposition of \cref{def:rhe} exists with $H=1$ and no errors. But $t\not\pO{\mathsf O,K}^{(p)}u$ for every growth class $\mathsf O$: take $\eta=\frac1{10}$, $C=1$, $\theta=\frac12$ and $n\ge\max(n_0(1),n_2,2)$, where $e^{n/10}p^{-n}\Gamma_e^{\,2}<\frac14$ for $n\ge n_2$. A $K$-sign restriction of $u^{\otimes n}=p^{-n}\unit1$ is $p^{-n}\beta$ with $\beta\in\{0\}\cup\{\pm e_\iota e_\kappa\}$, so the sum in \eqref{eq:pA-K} has house below $\frac14$, while $\house{\frac12-Z}=\frac12\house{1-2Z}\ge\frac12$ for every $Z\in\OK$, since $1-2Z$ is a nonzero algebraic integer ($\frac12\notin\OK$). So the left side of \eqref{eq:pA-K} is at least $\frac14>e^{-n}$. This is \cref{thm:itk43}(d) over $K$, with the lower bound on the house of a nonzero algebraic integer in place of $|\frac12-z|\ge\frac12$ for $z\in\Z$.
\end{remark}

\subsection{Ideals in place of the base}\label{sec:ideals}

After the numerical scales have been fixed as in \cref{rem:rhe-p-norm}(b), the base $p$ enters the arithmetic conditions of \cref{def:rhe} in two places: through the lattice $p^{\lceil cn\rceil}\OK$ of the high error and through the denominators $p^{Hn}$ of the local maps. Both may be replaced by powers of ideals, chosen independently. For a nonzero ideal $\mathfrak c$ of $\OK$ write $N(\mathfrak c)=|\OK/\mathfrak c|$ for its norm and $\mathfrak c^{-1}=\{x\in K:x\mathfrak c\subseteq\OK\}$ for its inverse; then $\OK\subseteq\mathfrak c^{-1}$, $\mathfrak c^{-1}\mathfrak c=\OK$, $N(\mathfrak c)\in\mathfrak c$ and $N(\mathfrak c^k)=N(\mathfrak c)^k$, and we write $\mathfrak c^{-k}$ for $(\mathfrak c^k)^{-1}$.

\begin{definition}[The comparison for a pair of ideals]\label{def:ideal}
Let $\mathfrak a,\mathfrak b$ be nonzero proper ideals of $\OK$. For $\OK$-tensors $t,u$ on $|V|\ge2$ legs, $t\pIdeal u$ holds if for all $c,\varepsilon>0$ there are $H,N\in\N$ such that for all $n\ge N$ there is a decomposition \eqref{eq:rhe} with $m\le2^{\varepsilon n}$ terms, local maps $M_{i,v}$ with entries in $\mathfrak b^{-Hn}$ and $\house{M_{i,v}}\le2^{Hn}$, and errors with $\Ehigh(x)\in\mathfrak a^{\lceil cn\rceil}$ and $\house{\Elow(x)}\le2^{-cn}$ for all $x$.
\end{definition}

Since $(p\OK)^{-Hn}=p^{-Hn}\OK$, the relation $\preceq_{p\OK,p\OK}$ is $\pRHEp Kp$ with the scales of \cref{rem:rhe-p-norm}(b); in particular $\preceq_{2\OK,2\OK}$ is $\pRHE K$. As in \cref{rem:rhe-p-norm}(a), $c$ may be taken in $\N$, since $\mathfrak a^{\lceil c\rceil n}\subseteq\mathfrak a^{\lceil cn\rceil}$.

\begin{lemma}[Approximation in an inverse ideal]\label{lem:minkowski}
There is a constant $C_M\ge1$ depending on $K$ only such that for every nonzero ideal $\mathfrak c$ of $\OK$ and every $\theta\in\R$ there is $\lambda\in\mathfrak c^{-1}$ with $\house{\theta-\lambda}\le C_MN(\mathfrak c)^{-1/d_K}$.
\end{lemma}

\begin{proof}
The fractional ideal $\mathfrak c^{-1}$ is a full lattice in $\KR$ whose covolume is $N(\mathfrak c)^{-1}$ times that of $\OK$. By Minkowski's convex body theorem \cite[Ch.~I, \S\S4--5]{Neukirch-ANT}, applied to the convex symmetric set $\{x\in\KR:\house x<R\}$, whose volume is a constant of $K$ times $R^{d_K}$, there is a constant $R_0\ge1$ of $K$ such that $\mathfrak c^{-1}$ contains an element $y\ne0$ with $\house y\le R_0N(\mathfrak c)^{-1/d_K}$. Choose $r\in\Q$ with $|\theta-r|\le N(\mathfrak c)^{-1/d_K}$ and $z\in\OK$ with $\house{y^{-1}r-z}\le\rho_K$, and put $\lambda:=yz\in\mathfrak c^{-1}$. Then $\house{\theta-\lambda}\le|\theta-r|+\house y\,\house{y^{-1}r-z}\le(1+\rho_KR_0)N(\mathfrak c)^{-1/d_K}$.
\end{proof}

\begin{theorem}[Independence of the ideals]\label{thm:ideal}
Let $K$ be a number field, $|V|\ge2$, let $t,u$ be $\OK$-tensors on $V$, and let $\mathfrak a,\mathfrak b$ be nonzero proper ideals of $\OK$. Then
\[t\pIdeal u\iff t\pRHE Ku.\]
Hence $\pIdeal$ does not depend on the pair $(\mathfrak a,\mathfrak b)$, and for $\mathfrak a=\mathfrak b=p\OK$ the statement is ${\pRHEp Kp}={\pRHE K}$ of \cref{thm:rhe-radix}.
\end{theorem}

\begin{proof}
Put $a:=N(\mathfrak a)$ and $b:=N(\mathfrak b)$. These are integers $\ge2$ with $a\in\mathfrak a$ and $b\in\mathfrak b$, so that $\mathfrak a^{-k}\subseteq a^{-k}\OK$ and $\mathfrak b^{-k}\subseteq b^{-k}\OK$ for $k\in\N$.

\emph{From $\pIdeal$ to $\pRHE K$.} Put $p:=ab$. We show $t\pAK Kpu$; then $t\pRHEp Kpu$ by \cref{lem:A-to-rhe} and $t\pRHE Ku$ by \cref{thm:rhe-radix}. The proof is that of \cref{lem:rhe-to-A} with a different splitting of the multiplier. Let $\eta>0$ be given and put $\varepsilon:=\eta/(2\ln2)$. Let $C\ge1$ be given and put $c_1:=\lceil\log_2\Gamma_t+(C+1)/\ln2\rceil$ and $c:=d_Kc_1\in\N$, so that $2^{-c}\le2^{-c_1}\Gamma_t\le e^{-(C+1)}$. Apply \cref{def:ideal} at $(c,\varepsilon)$ to obtain $H$ and $N$. Put $g:=\lceil\log_p\rho_K\rceil$, $\kappa_n:=\lfloor(c+2H)n+g+\log_pC_K\rfloor+1$ and $D_n:=d_K(p-1)\kappa_n$, and let $n_1\ge\max(N,\ln(\rho_K+C_M),1)$ be such that $e^{\eta n/2}D_n^{\,|V|}\le e^{\eta n}$ for all $n\ge n_1$. Fix $n\ge n_1$ and $\theta\in\R$, take the decomposition \eqref{eq:rhe} at this $n$ and write $P_n$ for its sum of product images. By \cref{lem:minkowski} with $\mathfrak c=\mathfrak a^{cn}$ there is $\lambda\in\mathfrak a^{-cn}$ with $\house{\theta-\lambda}\le C_Ma^{-cn/d_K}\le C_M2^{-c_1n}$. Choose $z\in\OK$ with $\house{\lambda-z}\le\rho_K$ and put $\theta_1:=\lambda-z\in\mathfrak a^{-cn}$. Then
\[\theta\,t^{\otimes n}=\underbrace{z\,t^{\otimes n}}_{Z_1}+\underbrace{\theta_1\Ehigh}_{Z_2}+\theta_1P_n+\underbrace{\theta_1\Elow+(\theta-\lambda)t^{\otimes n}}_{E}.\]
Here $Z_1$ is an $\OK$-tensor because $t$ is one, $Z_2$ is an $\OK$-tensor because $\mathfrak a^{-cn}\mathfrak a^{cn}=\OK$, and
\[\house{E(x)}\le\rho_K2^{-cn}+C_M2^{-c_1n}\Gamma_t^{\,n}\le(\rho_K+C_M)e^{-(C+1)n}\le e^{-Cn}.\]
By multilinearity in the leg $v_0$, as in (E2$_K$), $\theta_1P_n=\sum_{i<m}(\bigotimes_vM'_{i,v})u^{\otimes n}$ with $M'_{i,v_0}:=\theta_1M_{i,v_0}$ and $M'_{i,v}:=M_{i,v}$ for $v\ne v_0$. The entries of $M'_{i,v}$ lie in $\mathfrak a^{-cn}\mathfrak b^{-Hn}\subseteq p^{-(c+H)n}\OK$ and have house at most $\rho_K2^{Hn}\le p^{Hn+g}$. So (E4$_K$) applies with $h_0=(c+H)n$ and $h=Hn+g$ and writes each $M'_{i,v}$ as a sum of $D_n$ terms $p^{k-h_0}e_\iota S$ with sign matrices $S$. Expanding the products and sorting the terms by the sign of the exponent, as in the proof of \cref{lem:rhe-to-A}, gives \eqref{eq:pA-K} with at most $mD_n^{\,|V|}\le e^{\eta n}$ terms; this is where the integrality of $u$ is used. Neither the term bound nor $n_1$ depends on $\theta$.

\emph{From $\pRHE K$ to $\pIdeal$.} By \cref{lem:rhe-to-A} with $p=2$, $t\pAK K2u$. The proof is that of \cref{lem:A-to-rhe} with the coefficients replaced by elements of an inverse power of $\mathfrak b$. Let $c\in\N$ and $\varepsilon>0$ be given, put $\eta:=\varepsilon\ln2$ and $C:=\max(1,c\ln a+(c+1)\ln2)$, and take $n_0$ from \cref{def:pA-K}. Put
\[k_1:=\lceil\varepsilon+c\log_2a+c+2+\log_2\Gamma_u\rceil,\qquad\ell:=d_Kk_1,\qquad H:=\ell+\lceil c\log_2a\rceil+1,\]
and $N:=\max\big(\lceil n_0(C)\rceil,\lceil\log_2((1+C_M)\Gamma_e^{\,|V|})\rceil,1\big)$. For $n\ge N$ apply \eqref{eq:pA-K} with $\theta:=a^{-cn}$ and multiply by $a^{cn}$:
\[t^{\otimes n}=\sum_{j\le J}a^{cn}2^{-h_j}\Big(\bigotimes_vB_{j,v}\Big)u^{\otimes n}+a^{cn}Z+a^{cn}E,\qquad\house{a^{cn}E(x)}\le a^{cn}e^{-Cn}\le2^{-(c+1)n}.\]
For each $j$, \cref{lem:minkowski} with $\mathfrak c=\mathfrak b^{\ell n}$ gives $\lambda_j\in\mathfrak b^{-\ell n}$ with $\house{2^{-h_j}-\lambda_j}\le C_Mb^{-\ell n/d_K}\le C_M2^{-k_1n}$; the bound does not depend on $h_j$. By (E3$_K$) and $J\le2^{\varepsilon n}$, replacing every $2^{-h_j}$ by $\lambda_j$ changes the sum by a tensor of house at most
\[2^{\varepsilon n}a^{cn}C_M2^{-k_1n}\Gamma_e^{\,|V|}\Gamma_u^{\,n}\le C_M\Gamma_e^{\,|V|}2^{-(c+2)n}\le2^{-(c+1)n}.\]
Let $\Elow$ be $a^{cn}E$ plus this difference, so that $\house{\Elow(x)}\le2^{-cn}$, and $\Ehigh:=a^{cn}Z$, with entries in $a^{cn}\OK\subseteq\mathfrak a^{cn}$. Put $M_{j,v_0}:=a^{cn}\lambda_jB_{j,v_0}$ and $M_{j,v}:=B_{j,v}$ for $v\ne v_0$. The entries of the $B_{j,v}$ lie in $F_K\subset\OK$, so the entries of all $M_{j,v}$ lie in $\mathfrak b^{-\ell n}\subseteq\mathfrak b^{-Hn}$, and $\house{M_{j,v}}\le a^{cn}(1+C_M)\Gamma_e\le2^{Hn}$, since $\house{\lambda_j}\le1+C_M$. The number of terms is $J\le2^{\varepsilon n}$. The order of the choices is $(c,\varepsilon)\to(\eta,C)\to n_0\to(\ell,H,N)\to n$.
\end{proof}

\begin{remark}[Proper ideals]\label{rem:ideal-proper}
Read \cref{def:ideal} for arbitrary ideals. For $\mathfrak a=\OK$ every pair of $\OK$-tensors is related, with $\Ehigh=t^{\otimes n}$, whereas $\unit1\not\pRHE K0$, since $1\notin2\OK$. For $\mathfrak b=\OK$ the local maps are $\OK$-integral, and $\unit1\not\preceq_{\mathfrak a,\OK}a\unit1$ for $a=N(\mathfrak a)$ and one-point alphabets: in a decomposition $1=\mu a^n+\Ehigh+\Elow$ with $\mu\in\OK$ the low error is an algebraic integer of house below $1$, hence $0$, and $1\in a^n\OK+\mathfrak a^{\lceil cn\rceil}\subseteq\mathfrak a$ is impossible; but $\unit1\pRHE Ka\unit1$, with the map $a^{-n}$ rounded in $2^{-Hn}\OK$. So neither ideal may be the unit ideal in \cref{thm:ideal}.
\end{remark}

\section{Blocked comparison in every base}\label{sec:blocked}

The blocked comparison of \ADL{} requires the local maps to act on blocks of bounded length, through matrices from a finite catalogue, for every partition of the positions into seeds of bounded size. We define it in base $p$ and prove that it agrees with the $\OK[1/p]$-comparison for every integer $p\ge2$.

\begin{definition}[{The blocked comparison in base $p$; for $p=2$, \cite[Def.~A.2]{OAI-ADL}, \cite[\S B.2]{Eto-ITK}, extended to all number fields as coefficient fields, for rational inputs, in \cite{Gehring-MB}}]\label{def:blocked}
Fix a leg $v_0\in V$. For $\OK$-tensors $t,u$ on $|V|\ge2$ legs, the relation $t\pBKp Kpu$ holds if for all $c,\varepsilon>0$ and every integer $b\ge1$ there are $H_B,N\in\N$ and a finite catalogue $\mathcal C$ of $\OK$-integral matrices such that for all $n\ge N$ and every partition of $[n]$ into \emph{seeds} of size at most $b$ there is a decomposition \eqref{eq:rhe} with $m\le2^{\varepsilon n}$ terms, the error conditions of \cref{def:rhe}, and local maps of the following form. Each term $i$ carries a partition $\mathcal P_i$ of $[n]$ into blocks of bounded size, coarser than the seed partition, a matrix $M_{i,Q,v}\in\mathcal C$ for each block $Q\in\mathcal P_i$ and each leg $v$, acting on the positions of $Q$ at leg $v$, and a scalar $\lambda_i=k_i/p^{d_i}$ with $k_i\in\OK$ and an integer $d_i$ with $0\le d_i\le H_Bn$ and $\house{\lambda_i}\le p^{H_Bn}$; and
\[M_{i,v}=\bigotimes_{Q\in\mathcal P_i}M_{i,Q,v}\quad(v\ne v_0),\qquad M_{i,v_0}=\lambda_i\bigotimes_{Q\in\mathcal P_i}M_{i,Q,v_0},\]
with the product placed back on the original positions. The catalogue, the block-size bound, $H_B$ and $N$ may depend on $(t,u,K,c,\varepsilon,b,p)$ but not on $n$ or on the seed partition. We write $\pBK K$ for $\pBKp K2$.
\end{definition}

The scalar $\lambda_i$ thus multiplies the term once; absorbing it at the leg $v_0$ is the convention (E2). The condition on $\lambda_i$ is the denominator condition of \cref{def:rhe}, applied to the scalars as well as to the maps; by \cref{rem:rhe-p-norm}(c), applied to the $1\times1$ matrix $(\lambda_i)$, the other two readings give the same relation, with $d_i:=\lceil H_B\log_2p\rceil n$ and $k_i:=p^{d_i}\lambda_i$ in the return direction. The copy bound in \ADL{} is $e^{\varepsilon n}$; under $\forall\varepsilon$ this is the same relation.

\begin{proposition}[{For $p=2$: \cite[Lemma~A.3]{OAI-ADL} for rational tensors; \cite[\S B.2]{Eto-ITK}; \cite[\S6]{Gehring-MB}}]\label{prop:B-in-RHE}
On $\OK$-tensors, ${\pBKp Kp}\subseteq{\pRHEp Kp}$ for every integer $p\ge2$.
\end{proposition}

\begin{proof}
Take the blocked certificate for $b=1$. At each leg, the tensor product of the block matrices of a term is one $\OK$-matrix on words; its entries are products of at most $n$ catalogue entries, hence of house $\le\kappa^n$ for a constant $\kappa\ge1$ depending on the catalogue. At the leg $v_0$ it is multiplied by $\lambda_i=k_i/p^{d_i}$, and $p^{H_Bn}M_{i,v_0}=p^{H_Bn-d_i}k_i\cdot(\OK\text{-integral})$ is $\OK$-integral because $d_i\le H_Bn$. The height rate is $H_B+\lceil\log_p\kappa\rceil$, and the error conditions are those of \cref{def:rhe}.
\end{proof}

\begin{theorem}[{The blocked and the $\OK[1/p]$-comparison agree in every base}]\label{thm:rhe-blocked-p}
Let $K$ be a number field, $|V|\ge2$, let $t,u$ be $\OK$-tensors and let $p\ge2$ be an integer, prime or not. Then $t\pRHEp Kpu\iff t\pBKp Kpu$. The blocked certificate can be taken with $\OK$-integral block matrices from a finite catalogue, one scalar $\lambda_i\in p^{-an}\OK$ per term, for an integer $a$ independent of $n$ and of the seed partition, and all blocks of a term of one common length $\ell$, except for a single remainder block of length at most $b\ell$ determined by the seed partition. Together with \cref{thm:rhe-radix}, ${\pBKp Kp}={\pBKp Kq}={\pRHE K}={\pBK K}$ on $\OK$-tensors for all integers $p,q\ge2$.
\end{theorem}

The known cases for $p=2$ are described after \cref{thmC}. For the tensors needed in \RHE, the passage from the comparison of \RHE{} to maps on bounded blocks, with independent cutoffs for size and divisibility and a sparse use of the errors, is \cite[\S3.2.2.3]{OAI-RHE}. The proof below runs Gehring's three stages for rational tensors, ordered powers, common coarsening and construction of the certificate \cite[\S\S3--5]{Gehring-MB}, over $\OK$ and in base $p$ (the ordered-power argument is credited in \cite[\S3]{Gehring-MB} to OpenAI's Lean power construction). The combinatorics of words does not involve the coefficient ring or the base and is taken from \cite[\S\S3--5]{Gehring-MB} unchanged.

The idea is to take one $\pRHEp Kp$-certificate at a fixed power $\ell$, write its maps through a finite catalogue of $\OK$-integral matrices, products of sign matrices with elements of an integral basis, and raise the resulting identity for $t^{\otimes\ell}$ to the power $N$. Expanding gives words in the approximants and the two errors; words with many error letters are absorbed in the errors, and the remaining words are products of catalogue images over blocks of length $\ell$. The block structure is then aligned with any given seed partition by grouping seeds into blocks of length $\ell$. Write $s:=|V|$ and $D_X:=\prod_v|X_v|$, and let $\Gamma_t$, $\Gamma_u$, $\Gamma_e$, $C_K$, $\rho_K$ and $(e_\iota)$ be as in \cref{sec:radixK}; $\Gamma_t$ and $\Gamma_u$ are the house versions of Gehring's $U$ and $W$. To keep the two height rates apart we write $H$ for the rate of the given $\pRHEp Kp$-certificate and $H_B$ for the rate of the blocked certificate to be constructed.

The facts about $p$ that are used are the base-$p$ expansion of rational integers, through (E4$_K$); the inclusions $p^{a}\OK\cdot p^{b}\OK\subseteq p^{a+b}\OK$ for $a,b\in\Z$ and $p^{e}\OK\subseteq p^{e'}\OK$ for integers $e\ge e'$, which are inclusions of principal fractional ideals; the inequality $2^{x}\le p^{x}$ for $x\ge0$, at the places where a count in base $2$ meets a scale in base $p$; and $N_{K/\Q}(p^{k}z)=p^{kd_K}N_{K/\Q}(z)$. No primality of $p$, no valuation and no coprimality is used, and the divisibility of $p^{Hn}M_{i,v}$ is part of \cref{def:rhe}, so no analogue of \cref{lem:digits} is needed.

\begin{proof}[Proof of \cref{thm:rhe-blocked-p}]
The last sentence follows from the first and \cref{thm:rhe-radix}: ${\pBKp Kp}={\pRHEp Kp}={\pRHEp Kq}={\pBKp Kq}$, and $q=2$ gives ${\pRHE K}={\pBK K}$. The implication ``$\Leftarrow$'' is \cref{prop:B-in-RHE}. For ``$\Rightarrow$'' let $t\pRHEp Kpu$ and let $(c,\varepsilon,b)$ be given; by \cref{rem:rhe-p-norm}(a) we may assume $c\in\N$, so that $p^{\lceil cn\rceil}=p^{cn}$.

\emph{Step 0 (degenerate cases).} If $t=0$ the empty sum is a certificate. Suppose $t\ne0$ and $u=0$. Then $t(x)^n-p^{cn}z=\Elow(x^n)$ for some $z\in\OK$ and some $x$ with $t(x)\ne0$; the left side is an algebraic integer of house below $1$, hence $0$, so $t(x)^n=p^{cn}z$ with $z\ne0$ and $|N_{K/\Q}(t(x))|^n=p^{cnd_K}|N_{K/\Q}(z)|\ge p^{cnd_K}$. Since $c$ is arbitrary, choosing $p^{cd_K}>|N_{K/\Q}(t(x))|$ gives a contradiction; hence $u\ne0$. From now on $t\ne0$ and $u\ne0$.

\emph{Step 1 (parameter selection).} The parameters are chosen in the order
\begin{multline*}
(c,\varepsilon,b)\ \to\ (c',\varrho)\ \to\ (\eta,\delta)\ \to\ (A,J,B,C)\ \to\ (H,n_1)\ \to\ (H',\tau)\\
\to\ \ell\ \to\ (\mathcal C,h)\ \to\ (a,H_B)\ \to\ n_0\ \to\ n,
\end{multline*}
each depending only on the ones before it. Put $c':=c+1$ and choose $\varrho$, $\eta$, $\delta$ and integers $A,J,B,C$ with
\begin{align*}
&1/\varrho<\varepsilon/2,\qquad 0<\delta<1,\qquad \eta>0,\qquad \eta+2\delta\log_2D_X<1/\varrho,\\
&A\delta>c'+1+\log_p(\Gamma_t+1),\qquad J>A+1+\eta+\log_p\Gamma_u,\qquad B\delta>J+c',\qquad C\ge\max(A+1,B),
\end{align*}
the choices of \cite[\S3]{Gehring-MB} with $\log_2$ replaced by $\log_p$. These precede the height rate. Now apply the hypothesis at precision $C$ and rate $\eta/2$: it gives $H$ and a threshold $n_1$, which depend on $(t,u,K,C,\eta,p)$ and not on any block length. Put
\[H':=2H+\lceil\log_pC_K\rceil+1,\qquad \tau:=J-A-1-\eta-\log_p\Gamma_u>0.\]
Only then choose the block length $\ell$ (the $q$ of \cite{Gehring-MB}): a multiple of $\operatorname{lcm}(1,\dots,b)$ with $\ell\ge n_1$ so large that
\begin{equation}\label{eq:Q}
2^{\eta \ell/2}\big(d_K(p-1)H'\ell\big)^{s}\le2^{\eta \ell},\qquad \log_23+\eta \ell+2\delta \ell\log_2D_X\le \ell/\varrho,\qquad s\log_p\Gamma_e\le\tau \ell.
\end{equation}
All three hold for $\ell$ large because $H'$ is already fixed, the left side of the first being $2^{\eta \ell/2}$ times a polynomial in $\ell$. The catalogue $\mathcal C$ is defined in Step 2, the rate $h$, the rounding exponent $a$ and the output rate $H_B$ in Step 5, and the threshold $n_0$ in Step 6; each depends only on the parameters chosen before it, and $n\ge n_0$ comes last. None of $\ell$, $\mathcal C$, $h$, $a$, $H_B$, $n_0$ depends on $n$ or on the seed partition.

\emph{Step 2 (digits and the catalogue).} At the power $\ell$ the hypothesis gives $t^{\otimes \ell}=\sum_{i<m_0}P_i'+G_0+L_0'$ with $P_i'=(\bigotimes_vM_{i,v})u^{\otimes \ell}$, $m_0\le2^{\eta \ell/2}$, $G_0\in p^{C\ell}\OK$, $\house{L_0'}\le p^{-C\ell}$, and entries $\alpha/p^{H\ell}$ with $\alpha\in\OK$, $\house\alpha\le p^{2H\ell}$. By (E4$_K$) with $h_0=h=H\ell$, each local map is a sum
\[M_{i,v}=\sum_{\iota\le d_K}\ \sum_{k<\kappa_\ell}\ \sum_{l<p}p^{\,k-H\ell}\,e_{\iota}S_{i,v,\iota,k,l},\qquad \kappa_\ell=\lfloor2H\ell+\log_pC_K\rfloor+1\le H'\ell,\]
with $d_K(p-1)\kappa_\ell$ sign matrices $S_{i,v,\iota,k,l}\in\{-1,0,1\}^{X_v^\ell\times Y_v^\ell}$ and exponents $k-H\ell\in[-H\ell,H'\ell]$; the digits are split unarily, whence the factor $p-1$. The \emph{catalogue} consists of the $\OK$-integral matrices $e_\iota S$ with $S$ a sign matrix of this shape, of the coordinate matrices $E_{x,v}$ of Step 5 for block lengths $\ell$ and $r\le b\ell$, and of the products of these with the finitely many simultaneous permutation matrices that restore the order inside a block (a bijection between a block and $[\ell]$, applied simultaneously to all legs and to both tensors, is an identification), so that every block matrix of the certificate is an element of $\mathcal C$; it is finite once $\ell$ is fixed and depends on $(t,u,K,c,\varepsilon,b,p)$ only. Every catalogue entry has house at most $\Gamma_e$. Expanding the product over the legs writes each $P_i'$ as a sum of terms $p^{j}(\bigotimes_ve_{\iota_v}S_v)u^{\otimes \ell}$ with $|j|\le sH'\ell$; the powers $p^j$ go into the scalar of the term, and the number of terms is at most $m_0\big(d_K(p-1)H'\ell\big)^{s}\le2^{\eta \ell}$ by the first condition in \eqref{eq:Q}. A term with exponent $j$ has house at most $p^j\Gamma_e^{\,s}\Gamma_u^{\,\ell}$ by (E3$_K$), and there are at most $2^{\eta\ell}\le p^{\eta\ell}$ terms, so moving the terms of exponent below $-J\ell$ into the low error costs at most $p^{\,\ell(\eta-J+\log_p\Gamma_u)+s\log_p\Gamma_e}\le p^{\,\ell(\eta-J+\log_p\Gamma_u+\tau)}=p^{-(A+1)\ell}$ by the third condition in \eqref{eq:Q}; together with $\house{L_0'}\le p^{-C\ell}\le p^{-(A+1)\ell}$ and $C\ge B$ we arrive at
\begin{equation}\label{eq:step2}
t^{\otimes \ell}=\sum_{i<m_0'}P_i+G_0+L_0,\qquad m_0'\le2^{\eta \ell},\quad G_0\in p^{B\ell}\OK,\quad \house{L_0}\le2p^{-(A+1)\ell}\le p^{-A\ell}.
\end{equation}
Each $P_i$ has entries in $p^{-J\ell}\OK$, since its scalar is $p^j$ with $j\ge-J\ell$ and $(\bigotimes_ve_{\iota_v}S_v)u^{\otimes \ell}$ is $\OK$-valued by (E3$_K$). The low error $L_0$, which collects $L_0'$ and the moved terms, has denominators up to $p^{sH'\ell}$ by its construction; but \eqref{eq:step2} gives $L_0=t^{\otimes \ell}-\sum_iP_i-G_0$, so $L_0\in p^{-J\ell}\OK$ entrywise. The house of $G_0$, needed in Step 5, is bounded through $G_0=t^{\otimes \ell}-\sum_{i<m_0}P_i'-L_0'$ and $\house{P_i'}\le p^{sH\ell}\Gamma_u^{\,\ell}$: $\house{G_0}\le\Gamma_t^{\,\ell}+2^{\eta \ell/2}p^{sH\ell}\Gamma_u^{\,\ell}+1$, a constant once $\ell$ is fixed, which enters only the scalars and no error bound.

\emph{Step 3 (ordered powers, with estimates uniform over the embeddings).} Write $t_\ell:=t^{\otimes \ell}$ and regard the summands of \eqref{eq:step2} as an indexed alphabet $\mathfrak A=\{P_i\ (i<m_0'),\,G_0,\,L_0\}$, so that letters with equal values but different indices count separately. For a word $w=(w_1,\dots,w_N)\in\mathfrak A^N$ put $w^\otimes:=w_1\otimes\dots\otimes w_N$, with the factors in the order of the positions, and let $\operatorname{low}(w)$ and $\operatorname{high}(w)$ be the sets of positions $k$ with $w_k=L_0$ and with $w_k=G_0$. By multilinearity $t_\ell^{\otimes N}=\sum_{w\in\mathfrak A^N}w^\otimes$ (as in \cite[Lemma~2]{Gehring-MB}), and every word lies in exactly one of the classes
\[W_{\mathrm I}:\ |\operatorname{low}(w)|>\delta N;\qquad W_{\mathrm{II}}:\ |\operatorname{low}(w)|\le\delta N<|\operatorname{high}(w)|;\qquad W_{\mathrm{III}}:\ |\operatorname{low}(w)|,|\operatorname{high}(w)|\le\delta N.\]

(a) \emph{Many low letters: regrouping.} For $\Sigma\subseteq[N]$, the words with $\operatorname{low}(w)=\Sigma$ are those with $L_0$ at the positions in $\Sigma$ and an arbitrary letter of $\mathfrak A\setminus\{L_0\}$ at every other position. By \eqref{eq:step2} the letters other than $L_0$ add up to
\[\sum_{i<m_0'}P_i+G_0=t_\ell-L_0,\]
so multilinearity gives, with the factors in the order of the positions,
\[\sum_{\operatorname{low}(w)=\Sigma}w^\otimes=\bigotimes_{k=1}^NF_k^\Sigma,\qquad F_k^\Sigma=\begin{cases}L_0,&k\in\Sigma,\\t_\ell-L_0,&k\notin\Sigma,\end{cases}\qquad L_3:=\sum_{w\in W_{\mathrm I}}w^\otimes=\sum_{|\Sigma|>\delta N}\ \bigotimes_{k=1}^NF_k^\Sigma.\]
An entry of a tensor product is a product of entries and each $\sigma$ is a ring homomorphism, so $\house{X\otimes Y}\le\house X\,\house Y$ and $\house{X+Y}\le\house X+\house Y$. With $\house{t_\ell}\le\Gamma_t^{\,\ell}$, $\house{L_0}\le p^{-A\ell}\le1$ and hence $\house{t_\ell-L_0}\le(\Gamma_t+1)^\ell$, the sum over at most $2^N\le p^N$ sets $\Sigma$ gives
\[\house{L_3}\le2^N\,p^{-A\ell\delta N}(\Gamma_t+1)^{\ell N}\le p^{N(1-A\ell\delta+\ell\log_p(\Gamma_t+1))}\le p^{-c'\ell N},\]
because $A\delta>c'+1+\log_p(\Gamma_t+1)\ge c'+1/\ell+\log_p(\Gamma_t+1)$. The letters $P_i$ and $G_0$ do not occur in this bound. Their houses grow with the height rate $H$, which is chosen after $A$, so a bound word by word would make $A$ depend on $H$; the regrouping is what allows $A$ to precede the height rate. It is the regrouping of \cite[\S3, ``Many low factors'']{Gehring-MB}.

(b) \emph{Many high letters: divisibility.} Let $w\in W_{\mathrm{II}}$ and $g:=|\operatorname{high}(w)|>\delta N$. The letters at the positions in $\operatorname{high}(w)$ have entries in $p^{B\ell}\OK$, and all other letters, $P_i$ or $L_0$, have entries in $p^{-J\ell}\OK$ by Step 2; for the at most $\delta N$ letters $L_0$ in $w$ this divisibility, and not their house, is what is used. So $w^\otimes$ has entries in $p^e\OK$ with
\[e=B\ell g-J\ell(N-g)=\ell\big((B+J)g-JN\big)>\ell\big((B+J)\delta-J\big)N\ge \ell(B\delta-J)N>c'\ell N,\]
by $B\delta>J+c'$. Since $e$ and $c'\ell N$ are integers, $p^e\OK\subseteq p^{c'\ell N}\OK$, and $G_3:=\sum_{w\in W_{\mathrm{II}}}w^\otimes$ has entries in $p^{c'\ell N}\OK$. No house is used here: $G_3$ may be large at every embedding, which the high error allows; and no exact power of $p$ is computed, only a lower bound on the exponent, which is all that an inclusion of fractional ideals needs.

(c) \emph{Remaining words: count.} In each $w\in W_{\mathrm{III}}$ expand every letter $G_0$ and $L_0$ in the coordinate basis, $G_0=\sum_xG_0(x)e_x$ and $L_0=\sum_xL_0(x)e_x$ over the at most $D_X^{\,\ell}$ output words $x$ of length $\ell$. A resulting term is determined by the pattern of the $N$ positions ($P$, $G_0$ or $L_0$; at most $3^N$ patterns), the letter $P_i$ at each position of pattern $P$ (at most $2^{\eta \ell N}$ choices in all) and a coordinate at each of the at most $2\delta N$ other positions (at most $D_X^{2\delta \ell N}$ choices), so there are at most
\[3^N2^{\eta \ell N}D_X^{2\delta \ell N}\le2^{\ell N/\varrho}\]
terms, by the second condition of \eqref{eq:Q}, uniformly in $N$; this count does not involve the base.

Combining (a)--(c),
\[t^{\otimes \ell N}=\sum_ww+G_3+L_3,\qquad G_3\in p^{c'\ell N}\OK\ \text{entrywise},\quad\house{L_3}\le p^{-c'\ell N},\]
with at most $2^{\ell N/\varrho}$ words $w$, each a product over the $N$ blocks of letters $P_i$ or of coordinate letters $G_0(x)e_x$, $L_0(x)e_x$.

\emph{Step 4 (coarsening of the seed partition).} For a seed partition of $[n]$ into seeds of size $\le b$, bundle $\ell/s'$ complete seeds of each size $s'$ into blocks of length $\ell$, which is possible since $\operatorname{lcm}(1,\dots,b)\mid \ell$; what is left is, for each size $s'$, fewer than $\ell/s'$ seeds, that is at most $\ell-s'$ positions, so one remainder block of length $r\le\sum_{s'\le b}(\ell-s')<b\ell$, and $n=\ell N+r$. No seed is cut, so the block partition is coarser than the seed partition; the positions inside a block need not be consecutive, and a permutation matrix from the catalogue restores their order. For instance, for $b=3$, $\ell=6$ and $n=25$, the seed partition of \cite[Fig.~1]{Gehring-MB}, with three seeds of size $3$, four of size $2$ and eight of size $1$, is coarsened to three blocks of length $6$ and one remainder block of length $r=7\le b\ell=18$. This is the coarsening of \cite[\S4]{Gehring-MB}; it is combinatorics of $[n]$ and does not depend on the coefficient ring or on the base; both inequalities of Step 6 rest on $r<b\ell$.

\emph{Step 5 (letters as local maps; one rounding).} Fix $y_0$ with $u(y_0)\ne0$. For an output word $x$ of length $\nu$ let $E_{x,v}$ be the matrix with a single $1$ in row $x_v$ and column $(y_{0,v})^\nu$; then $E_xu^{\otimes \nu}=u(y_0)^\nu e_x$, so every letter is a scalar of $K$ times an $\OK$-integral local image of $u^{\otimes \ell}$ (or of $u^{\otimes r}$ for the remainder, which is expanded exactly, at a cost of $\le D_X^{b\ell}$ terms). Over $\Z$ the scalar $u(y_0)^{-\nu}$ has absolute value $\le1$; over $\OK$ one may have $|\sigma(u(y_0))|<1$ at some embedding, so $\house{u(y_0)^{-\nu}}\le C_u^{\nu}$ with $C_u:=\max(1,\house{u(y_0)^{-1}})\le\house{u(y_0)}^{d_K-1}$ (the norm of $u(y_0)$ is a nonzero integer). With $\ell$ fixed, the scalar of each letter has house at most
\[C_\ell:=p^{sH'\ell}\big(\house{G_0}+1\big)(\Gamma_tC_u)^{b\ell}:\]
the scalar $p^j$ of a letter $P_i$ has $|j|\le sH'\ell$, the exponents of the $s$ legs adding up, a coordinate letter $G_0(x)e_x$ or $L_0(x)e_x$ has the scalar $G_0(x)u(y_0)^{-\ell}$ or $L_0(x)u(y_0)^{-\ell}$, and a remainder letter has the scalar $t^{\otimes r}(x)u(y_0)^{-r}$ of house at most $(\Gamma_tC_u)^{b\ell}$; $C_\ell$ is finite by the bound on $\house{G_0}$ of Step 2. A word has at most $N+1$ letters, so the scalars of words have house $\le C_\ell^{\,N+1}\le p^{(\log_pC_\ell/\ell)\,n+\log_pC_\ell}$: linear in $n$, at a rate that depends on $\ell$ but not on $n$. This is why $H_B$ can only be fixed after $\ell$.

The sum now reads
\[t^{\otimes n}=\sum_{i<m}\mu_iZ_i+\Ehigh^{(0)}+\Elow^{(0)},\qquad m,\ \house{\mu_i},\ \house{Z_i}\le p^{hn},\]
with $\mu_i\in K$, $Z_i$ the tensor product over the blocks of catalogue images, and an integer $h$ depending on $\ell$ but not on $n$ (for $Z_i$ because a term has at most $n$ blocks from a finite catalogue, each image of house at most $\Gamma_e^{\,s}\Gamma_u^{|Q|}$ by (E3$_K$); for $m$ because $m\le D_X^{b\ell}2^{n/\varrho}\le D_X^{b\ell}p^{n/\varrho}$); $h$ is chosen so that these three bounds hold for every $n\ge1$, since $a$, which depends on $h$, is fixed before $n_0$. Round each $\mu_i$ to $\lambda_i\in p^{-an}\OK$, $a:=c+2h+2+\lceil\log_p\rho_K\rceil$, with $\house{\lambda_i-\mu_i}\le\rho_Kp^{-an}$ at all embeddings simultaneously; this is where $\OK$ being a full lattice in $\KR$ is used, whereas over $\Q$ one inequality serves all embeddings. The change goes into the low error, the high error is untouched, and
\[\house{\textstyle\sum_{i<m}(\lambda_i-\mu_i)Z_i}\le m\,\rho_Kp^{-an}\max_i\house{Z_i}\le\rho_Kp^{(2h-a)n}\le p^{-(c+2)n}.\] The $\lambda_i=k_i/p^{d_i}$ with $k_i\in\OK$, $d_i=an$ and $\house{\lambda_i}\le p^{hn}+1\le p^{(h+1)n}$ are the scalars of \cref{def:blocked} with $H_B:=\max(a,h+1)$.

\emph{Step 6 (verification of the certificate).} The certificate satisfies
\begin{align*}
\text{terms:}&\quad m\le D_X^{b\ell}2^{\ell N/\varrho}\le D_X^{b\ell}2^{\varepsilon n/2}\le2^{\varepsilon n};\\
\text{high error:}&\quad\text{entries in }p^{c'\ell N}\OK\subseteq p^{cn}\OK;\\
\text{low error:}&\quad\text{house}\le\Gamma_t^{\,r}p^{-c'\ell N}+p^{-(c+2)n}\le p^{-cn-1}+p^{-cn-2}\le p^{-cn};\\
\text{heights:}&\quad d_i\le an\le H_Bn,\qquad\house{\lambda_i}\le p^{H_Bn}.
\end{align*}
The first line uses $1/\varrho<\varepsilon/2$ and $n\ge2b\ell\log_2D_X/\varepsilon$. The second and third use $c'\ell N=(c+1)(n-r)\ge cn+1+r\log_p\Gamma_t$, valid for $n\ge b\ell(c+2+\log_p\Gamma_t)$ because $r\le b\ell$: the high error $G_3\otimes t^{\otimes r}$ keeps the divisibility of $G_3$, since $t^{\otimes r}$ is $\OK$-valued, and the low error consists of $L_3\otimes t^{\otimes r}$, of house $\le\Gamma_t^{\,r}p^{-c'\ell N}\le p^{-cn-1}$, and of the rounding error of Step 5. The threshold $n_0$ is the maximum of the finitely many thresholds above; in particular $n_0\ge b\ell>r$, so that $N\ge1$; it, like $\ell$, the catalogue and $H_B$, does not depend on the seed partition, which enters only through $r\le b\ell$. Every identity is an identity of $K$-tensors and every bound a bound on the house, so one certificate serves all embeddings.
\end{proof}

\section{Consequences}\label{sec:one}

\subsection{Field, scalars and the preorder property}\label{sec:support}

\begin{proposition}[Independence of the field]\label{thm:field-indep}
Let $K\subseteq K'$ be number fields, let $p\ge2$ be an integer and let $t,u$ be $\OK$-tensors on $|V|\ge2$ legs. Then $t\pRHEp Kpu\iff t\pRHEp{K'}pu$, and likewise for the blocked comparison by \cref{thm:rhe-blocked-p}.
\end{proposition}

For the blocked comparison in base $2$ this is \cite[Prop.~17.1]{Kwok-IT}, and with \cite[Thm.~17.10 or Prop.~17.11]{Kwok-IT}, or with \cref{thm:rhe-blocked-p}, it gives the unblocked statement; for rational inputs and $K=\Q$ the descent is \cite[\S7]{Gehring-MB}. The retraction below is constructed as in \cite[Prop.~17.1]{Kwok-IT}; what is added here is the dual-basis expansion of the maps on whole legs, which avoids the block structure. For $\pRHEp Kp$ the nontrivial direction is the descent from $K'$ to $K$: one wants to apply to every entry of a $K'$-certificate a $K$-linear map $\pi:K'\to K$ with $\pi(1)=1$, so that the target and the supply are unchanged, which sends $O_{K'}$ into $\OK$, so that the high error keeps its divisibility and no denominators outside $\OK[1/p]$ appear, and which is bounded for the house. For $K=\Q$ a coordinate of an integral basis serves \cite[\S6]{Gehring-MB}; for general $K$ the ring $O_{K'}$ need not be free over $\OK$, and a $K$-linear $\pi$ with $\pi(1)=1$ need not map $O_{K'}$ into $\OK$: the normalized trace $\frac1{[K':K]}\operatorname{Tr}_{K'/K}$ sends $2\cos(2\pi/7)$ to $-\frac13$ when $K=\Q$. What replaces the integral basis is projectivity over the Dedekind ring $\OK$, used twice: the quotient $O_{K'}/\OK$ is finitely generated and torsion-free, hence projective, so the inclusion $\OK\subseteq O_{K'}$ splits and gives the retraction; and $O_{K'}$ itself is finitely generated and torsion-free, hence projective, so the dual basis lemma gives the finitely many $\OK$-linear forms by which a product of entries of several local maps is expanded.

\begin{proof}
The implication ``$\Rightarrow$'' holds because a $K$-certificate is a $K'$-certificate: $\OK[1/p]\subseteq O_{K'}[1/p]$, $p^{\lceil cn\rceil}\OK\subseteq p^{\lceil cn\rceil}O_{K'}$, and every embedding of $K'$ restricts to one of $K$.

\emph{The descent map.} For ``$\Leftarrow$'' we first construct an $\OK$-linear retraction. The quotient $O_{K'}/\OK$ is torsion-free ($x\in O_{K'}$, $0\ne a\in\OK$, $ax\in\OK$ imply $x\in K\cap O_{K'}=\OK$) and finitely generated over the Dedekind ring $\OK$, hence projective \cite[\S1]{Milnor-K}. So $0\to\OK\to O_{K'}\to O_{K'}/\OK\to0$ splits, and there is an $\OK$-linear retraction $\pi:O_{K'}\to\OK$ with $\pi(1)=1$; extend it $K$-linearly to $K'\to K$. Every $K$-linear map $\psi:K'\to K$ has the form $x\mapsto\operatorname{Tr}_{K'/K}(\alpha_\psi x)$ for some $\alpha_\psi\in K'$, so $\house{\psi(x)}\le C_\psi\house x$ with $C_\psi=\max_\sigma\sum_{\sigma'|\sigma}|\sigma'(\alpha_\psi)|$, and $\psi$, being $K$-linear, is $\Z[1/p]$-linear, so if it maps $O_{K'}$ into $\OK$ it creates no new denominators. By the dual basis lemma \cite[(2.9) and (2.11)]{Lam-LMR} for the finitely generated projective module $O_{K'}$ there are $f_1,\dots,f_\nu\in O_{K'}$ and $\OK$-linear $s_g:O_{K'}\to\OK$ with $x=\sum_gs_g(x)f_g$; extend the $s_g$ $K$-linearly to $K'\to K$, so that they apply to the entries of the local maps, which lie in $O_{K'}[1/p]$. Let $C_0$ be the maximum of $C_\psi$ over $\psi\in\{\pi,s_1,\dots,s_\nu\}$ and $C_1:=\max_g\house{\pi(\prod_vf_{g(v)})}$ over the maps $g:V\to[\nu]$; both are constants of $K'/K$ and $|V|$.

\emph{Projecting a certificate.} Apply $\pi$ entrywise to a $K'$-certificate. Since $t$ has entries in $\OK$, $\pi(t^{\otimes n})=t^{\otimes n}$. An entry of a product image is $\sum_yu^{\otimes n}(y)\prod_vM_v(x_v,y_v)$ with $u^{\otimes n}(y)\in\OK$, so by $\OK$-linearity $\pi$ acts on $\prod_vM_v(x_v,y_v)$ only, and
\[\pi\Big(\prod_vm_v\Big)=\sum_{g:V\to[\nu]}\Big(\prod_vs_{g(v)}(m_v)\Big)\pi\Big(\prod_vf_{g(v)}\Big),\qquad \pi\Big(\prod_vf_{g(v)}\Big)\in\OK.\]
Each term is a product image with the maps $s_{g(v)}\circ M_v$ at the legs and the scalar $\pi(\prod_vf_{g(v)})\in\OK$ absorbed into the map at the leg $v_0$ by (E2); the entries lie in $\OK[1/p]$ with the same denominators and have house $\le C_0\house{m_v}$, or $\le C_0C_1\house{m_v}$ at the leg $v_0$, so the height rate grows by at most $1$ for $n\ge\log_p(C_0C_1)$, and the number of terms grows by the factor $\nu^{|V|}$, absorbed by $\varepsilon/2\to\varepsilon$. Also $\pi(p^{\lceil cn\rceil}O_{K'})\subseteq p^{\lceil cn\rceil}\OK$, and the low error grows by the factor $C_0$, absorbed by requesting precision $c+a_0$ with $p^{a_0}\ge C_0$ on the $K'$ side.
\end{proof}

\begin{proposition}[Preorder property; asserted with a sketch in {\cite[\S3.2.1.3]{OAI-RHE}}, proved in {\cite[Lemma~17.9]{Kwok-IT}}, for the blocked comparison in {\cite[Lemma~17.2]{Kwok-IT}}]\label{thm:preorder}
Let $K$ be a number field, $|V|\ge2$ and $p\ge2$ an integer. On $\OK$-tensors on $V$, the relation $\pRHEp Kp$ is reflexive and transitive and contains exact $K$-restriction; and $s\pRHEp Kpt$, $s'\pRHEp Kpt'$ imply $s\oplus s'\pRHEp Kpt\oplus t'$ and $s\otimes s'\pRHEp Kpt\otimes t'$. Consequently $\pRHEp Kp$ induces a preorder, compatible with both operations, on the semiring of $\OK$-tensors on $V$ modulo mutual exact $K$-restriction. The same holds for $\pBKp Kp$.
\end{proposition}

\begin{proof}
For $p=2$, reflexivity is the one-term certificate with identity maps, and the inclusion of exact $K$-restriction, transitivity and the compatibility with $\oplus$ and $\otimes$ are \cite[Lemma~17.9]{Kwok-IT}, whose direct-sum step uses the device of \cite[\S3.2.1.3]{OAI-RHE} and \cite[Lemma~A.3]{OAI-ADL}, an exact decomposition of the words with few letters from the first summand through one nonzero entry of the supply, with the scalars rounded in $\OK$ at the end; for the blocked comparison the property is \cite[Lemma~17.2]{Kwok-IT}, from \cite[Lemma~A.3]{OAI-ADL}; for $K=\Q$ the statements are \cite[Lemma~5.2]{OAI-ATG}. For an arbitrary base $p$, ${\pRHEp Kp}={\pRHE K}$ on $\OK$-tensors by \cref{thm:rhe-radix}, and $\oplus$ and $\otimes$ preserve $\OK$-tensors, while the restriction clause concerns two $\OK$-tensors, so every statement transfers; the transfer to $\pBKp Kp$ is \cref{thm:rhe-blocked-p}. If $s$ and $s'$ are exact $K$-restrictions of each other, then $s\preceq t\iff s'\preceq t$ by the inclusion of exact restriction and transitivity, and similarly on the right; so the relation descends to the quotient.
\end{proof}

\begin{corollary}[A relation on $\Qbar$-tensors]\label{thm:qbar}
For $\Qbar$-tensors $x,y$ on $|V|\ge2$ legs, choose a number field $K$ containing all their entries, scalars $a,b\in K^\times$ such that $ax$ and $by$ are $\OK$-tensors, and an integer $p\ge2$, and put $x\pMQbar y:\iff ax\pRHEp Kp\,by$.
\textup{(a)} This does not depend on $K$, $a$, $b$ or $p$, and $\pBKp Kp$ may be used in place of $\pRHEp Kp$.
\textup{(b)} On rational tensors $\pMQbar$ coincides with $\pMp p$ for every $p$.
\textup{(c)} The relation $\pMQbar$ is a preorder on $\Qbar$-tensors, and $x\preceq y$, $x'\preceq y'$ imply $x\oplus x'\preceq y\oplus y'$ and $x\otimes x'\preceq y\otimes y'$.
\end{corollary}

Parts (a)--(c) combine \cite[\S2, \S\S6--7]{Gehring-MB} and \cite[Prop.~17.1, Lemma~17.9, Thm.~17.10]{Kwok-IT} with \cref{thm:rhe-radix,thm:rhe-blocked-p}. By \cref{thm:ideal}, in the definition of $\pMQbar$ the relation $\pRHEp Kp$ may also be replaced by $\pIdeal$ for any nonzero proper ideals $\mathfrak a,\mathfrak b$ of $\OK$. So $\pMQbar$ does not depend on the field, on the scalars, on the integer base, on the blocked or unblocked form in an integer base, or, in the unblocked form, on the two ideals.

\begin{proof}
(a) Of $K$, \cref{thm:field-indep} applied to two admissible fields inside their compositum, where \cref{lem:scaling-K} then compares the two pairs of scalars; of $p$, \cref{thm:rhe-radix}; and the blocked form gives the same relation by \cref{thm:rhe-blocked-p}.

(b) Let $x,y$ be rational and choose integers $\alpha,\beta\ge1$ such that $\alpha x$ and $\beta y$ are integral. By (a) we may take $K=\Q$, the scalars $\alpha,\beta$ and $p=2$, so that $x\pMQbar y$ if and only if $\alpha x\pRHE\Q\,\beta y$. On integral tensors ${\pRHE\Q}={\pM}$: for $K=\Q$ the house is the absolute value, the condition that $2^{Hn}M$ be integral is the denominator bound of \cref{def:pM}, the $m$ terms of \eqref{eq:rhe} are bundled into one restriction of $\unit m\otimes T^{\otimes n}$ by (E1), and $c$ may be taken in $\N$ by \cref{rem:rhe-p-norm}(a) (\cref{rem:rhe-p-norm}(d); also noted in \cite[proof of Thm.~3.27]{OAI-RHE} and \cite[\S9.5]{Eto-ITK}). Hence $x\pMQbar y$ if and only if $\alpha x\pM\beta y$, which by \cref{lem:scaling} is equivalent to $x\pM y$; \cref{thm:base-indep} gives the other bases.

(c) By \cref{thm:preorder}, $\pRHE K$ is, for every number field $K$, reflexive and transitive on $\OK$-tensors, and $t\preceq u$, $t'\preceq u'$ imply $t\oplus t'\preceq u\oplus u'$ and $t\otimes t'\preceq u\otimes u'$. Given finitely many $\Qbar$-tensors, choose one $K$ containing all their entries and one scalar $a\in\OK\setminus\{0\}$ clearing all their denominators. Then $x\pMQbar y\pMQbar z$ reads $ax\pRHE K\,ay\pRHE K\,az$, and transitivity of $\pRHE K$ gives $ax\pRHE K\,az$; likewise $a(x\oplus x')=ax\oplus ax'$ and $a^2(x\otimes x')=ax\otimes ax'$ reduce compatibility with $\oplus$ and $\otimes$ to that of $\pRHE K$, and (a) removes the dependence on the choices.
\end{proof}

\begin{remark}[Prime ideals and single places]\label{rem:notfollow}
Requiring a small low error at only some of the archimedean places can make the relation total (\cite[Rem.~B.1(d)]{Eto-ITK}: when $\sqrt2\in K$, at a place $w$ with $w(\sqrt2)=\sqrt2$, via the unit $\sqrt2-1$). So, for fields containing $\sqrt2$, the condition at all places in \cref{def:rhe} cannot be weakened to a single place. Measuring the high error by a prime ideal instead of by a rational integer does not change the relation (\cref{thm:ideal}; see \cref{sec:open}).
\end{remark}

\subsection{Equivalent formulations}\label{sec:onequestion}

Asymptotic restriction does not depend on a finite extension of the field: if $S^{\otimes n}$ is a $K$-restriction of $\unit m\otimes T^{\otimes n}$ for rational $S,T$, applying a $\Q$-linear $\pi:K\to\Q$ with $\pi(1)=1$ entrywise gives a rational restriction of at most $[K:\Q]^{|V|}$ copies of $\unit m\otimes T^{\otimes n}$ \cite[\S4, ``The role of the field'']{Gehring-Q47}. The single-copy relation does depend on the field: the $2\times2\times2$ tensor $E$ with leg-$1$ slices $I_2$ and $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$, whose pencil has determinant $x^2+y^2$, is not a restriction of $\unit2$ over $\R$ but is equivalent to $\unit2$ over $\Q(i)$; hence $E\asym\unit2\asym E$ over $\Q$ \cite[\S4]{Gehring-Q47}, and by \cref{prop:asym-in-M} the pair is also $\pM$-equivalent.

\begin{proposition}[One relation on rational tensors]\label{prop:one}
Let $S,T$ be rational tensors on $|V|\ge2$ legs. The following statements are equivalent: \textup{(i)} $S\pM T$; \textup{(ii)} $S\pMp pT$ for some integer $p\ge2$; \textup{(iii)} $S\pMp pT$ for every integer $p\ge2$; \textup{(iv)} $aS\pRHEp Kp\,bT$ for some admissible $(K,a,b)$ and some integer $p\ge2$; \textup{(v)} $aS\pRHEp Kp\,bT$ for every admissible $(K,a,b)$ and every integer $p\ge2$; \textup{(vi)} the statements \textup{(iv)} and \textup{(v)} with $\pBKp Kp$ in place of $\pRHEp Kp$. Here $(K,a,b)$ is admissible if $K$ is a number field and $a,b\in K^\times$ are such that $aS$ and $bT$ are $\OK$-tensors. Moreover $S\asym T$ over $\Q$ if and only if $S\asym T$ over any number field.
\end{proposition}

\begin{proof}
The equivalence of (i), (ii) and (iii) is \cref{thm:base-indep}. For (i), (iv) and (v): by \cref{thm:rhe-radix} the base in (iv) and (v) may be taken to be $2$; then ${\pRHE\Q}={\pM}$ on integral tensors (proof of \cref{thm:qbar}(b)), \cref{lem:scaling,lem:scaling-K} pass to the rational tensors $S,T$ and to the multiples $aS,bT$, and \cref{thm:field-indep} changes the field; for rational inputs in base $2$ this is also \cite[\S\S6--7]{Gehring-MB}. The equivalence of (iv) and (v) with (vi) is \cref{thm:rhe-blocked-p}, or \cite[Thm.~1]{Gehring-MB} for rational inputs in base $2$. The last sentence is the descent of asymptotic restriction recalled above.
\end{proof}

By \cref{thm:ideal}, the statements (iv) and (v) are also equivalent to the same statements with $\pIdeal$ in place of $\pRHEp Kp$, for some, respectively for every, pair of nonzero proper ideals $\mathfrak a,\mathfrak b$ of $\OK$.

\begin{proof}[Proof of \cref{corD}]
By \cref{prop:one} the relations in (i)--(vi) agree on rational tensors, and so do the relations $\asym$ over the number fields; hence each inclusion ``$\preceq\ \subseteq\ \asym$'' has the same truth value.
\end{proof}

\subsection{Scope of the results}\label{sec:open}

By \cref{prop:one}, a proof of $S\pM T$ for rational $S,T$, or of its negation, may be carried out in any base and over any number field, with or without block structure. The results of this paper concern the comparison itself and not its relation to $\asym$; the following paragraphs record where they apply and where they do not.

\emph{Prime ideals.} Let $\mathfrak p$ be a prime ideal of $\OK$ above $2$, and let $\preceq_{\mathfrak p}$ denote \cref{def:rhe} with $p=2$, maps over $\OK[1/2]$ and the high error in $\mathfrak p^{\lceil cn\rceil}$ instead of $2^{\lceil cn\rceil}\OK$. This is the relation $\preceq_{\mathfrak p,2\OK}$ of \cref{def:ideal}, so ${\preceq_{\mathfrak p}}={\pRHE K}$ on $\OK$-tensors by \cref{thm:ideal}, whether or not $\mathfrak p$ is the only prime above $2$ and whether or not it is principal; in particular $\preceq_{\mathfrak p}$ does not depend on $\mathfrak p$. \Cref{thm:ideal} concerns the comparison of \cref{def:rhe} only: the blocked comparison of \cref{def:blocked} with the high error in $\mathfrak p^{\lceil cn\rceil}$ is not treated, since in the proof of \cref{thm:rhe-blocked-p} the divisibility count of Step 3 is not automatic when $2$ has prime factors other than $\mathfrak p$.

\emph{Arithmetic comparison versus asymptotic restriction on algebraic tensors.} Write $\asym_K$ for asymptotic restriction with $K$-linear maps. The results of this paper do not address the inclusion ${\pRHE K}\subseteq{\asym_K}$ on $\OK$-tensors with at least three legs. By \cite[Cor.~17.13 and the discussion following it]{Kwok-IT}, for each number of legs this inclusion holds if and only if the question of ITK has a positive answer for that number of legs. For a fixed pair $t,u$, neither side changes when $K$ is enlarged (\cref{thm:field-indep}; for $\asym_K$, the projection argument of \cref{sec:onequestion} with a $K$-linear $\pi:K'\to K$, $\pi(1)=1$), and the left side does not change with the base (\cref{thm:rhe-radix}).

\emph{Algebraic versus rational inputs.} Restricted to rational tensors the inclusion of the previous paragraph is the question of ITK (\cref{prop:one}). The converse reduction is due to Kwok \cite[(17.7), Cor.~17.13 and the discussion following it]{Kwok-IT}. For a pair $t,u$ of $\OK$-tensors with $d=[K:\Q]$, he constructs $d$ pairs of rational tensors on the same legs from the traces $\operatorname{Tr}_{K/\Q}$ of the products $t^{\otimes a}\otimes u^{\otimes(i-a)}$, by direct sums and products, such that $t\pRHE Ku$ holds if and only if every pair satisfies $\pM$, and $t\asym_Ku$ holds if and only if every pair satisfies $\asym$; the first equivalence combines Gehring's theorem over $\Q$ \cite[Thm.~1]{Gehring-MB}, \cite[Thm.~17.10]{Kwok-IT} or \cref{thm:rhe-blocked-p}, the spectral criterion for the blocked comparison \cite[Lemma~17.2]{Kwok-IT}, \cite[Lemma~A.4]{OAI-ADL}, the fact that every lift of a blocked-monotone spectral point is blocked-monotone \cite[Thm.~17.5]{Kwok-IT}, and the trace tests of \cite[Thm.~15.1]{Kwok-IT}, by Newton's identities.

\enlargethispage{3\baselineskip}
\section*{Formalization}
The theorems, propositions, lemmas and corollaries of this paper, with the exception of \cref{thm:duality}, which is quoted from the literature, and of \cref{prop:spec}, have been checked in Lean~4 against the Mathlib library, with no axioms beyond those of the Lean kernel. In the formalization the functionals of \cref{cor:flat} are an arbitrary family of monotone functionals, in place of the spectral points. The development was written with the tools named below and is available from the author on request.

\section*{Use of AI tools}
This work was carried out with AI tools under the author's direction. The reading of the sources, the derivations and the drafting of this paper were done with Anthropic's Claude models (Claude Fable~5.1 and~5.2 and Claude Opus, in Claude Code). The author is responsible for the content.

\bibliographystyle{amsplain-doi}
{\raggedright
\bibliography{refs_itk}\par}

\end{document}